\documentclass[runningheads,envcountsame,orivec,a4paper]{llncs}
\usepackage[a4paper,hmargin=25mm,vmargin=22mm]{geometry}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\relax\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb}
\usepackage[hidelinks,bookmarksdepth=2,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={The lattice kissing constant in dimension 11 equals 438},
  pdfauthor={Thijs Laarhoven},
  pdfsubject={The maximum number of shortest vectors in an eleven-dimensional Euclidean lattice},
  pdfkeywords={Lattice kissing number, minimal vectors, Poisson summation, Hermite constant, spherical codes}
}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\one}{\mathbf{1}}
\newcommand{\lat}{\kappa_{\mathrm{lat}}}
\newcommand{\Min}{\operatorname{Min}}

\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\sq}[1]{\norm{#1}^2}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\dd}{\operatorname{dist}}
\begin{document}
\title{The lattice kissing constant in dimension 11 equals 438}
\toctitle{The lattice kissing constant in dimension 11 equals 438}
\titlerunning{The lattice kissing constant in dimension 11 equals 438}
\author{Thijs Laarhoven}
\authorrunning{T. Laarhoven}
\institute{14 December 2026}
\maketitle

\begin{abstract}
We prove that an eleven-dimensional Euclidean lattice has at most
438 shortest nonzero vectors. The laminated lattice $\Lambda_{11}$
attains this bound. We use the lattice kissing bound in dimension ten
and the Hermite bounds in dimensions ten and eleven, subject to the
computational assumptions of the earlier work.

Suppose that the lattice has at least 220 pairs of shortest vectors.
We first exclude sections of types $D_6$ and $E_6$. We then count
sums of shortest vectors modulo twice the lattice. Intersections of
$D_5$ sections limit how often these sums can coincide. Poisson
summation now gives a determinant smaller than the Hermite bound
permits. The same method gives an upper bound of 468 shortest
vectors without any of the three earlier bounds.
\end{abstract}

\noindent\hspace*{1cm}%
\begin{minipage}{\dimexpr\linewidth-2cm\relax}
\small
\textbf{AI disclosure.} AI systems, primarily \mbox{OpenAI ChatGPT 6.3 Astra},
carried out most of the work reported in this paper. This included developing
the proofs, deriving the numerical bounds, writing and running the verification
code, and drafting the manuscript. The author has not yet independently
verified all parts of this work.
\end{minipage}\par

\section{Introduction}

How many balls can touch a given ball in a lattice packing of equal
balls in $\R^{11}$? For a Euclidean lattice $L$, write $\Min(L)$ for
the set of its shortest nonzero vectors. Expanding the balls until
the first contacts occur, we see that the ball at the origin touches
exactly $|\Min(L)|$ other balls. The \emph{lattice kissing constant}
in dimension $n$ is
\[
                 \lat(n)=\max_{\rank L=n}|\Min(L)|.
\]
We allow arbitrary real lattices and count both signs. A
\emph{shortest line} is a pair $\{x,-x\}\subseteq\Min(L)$.

Watson~\cite{Watson} determined $\lat(n)$ through dimension nine,
where $\lat(9)=272$. In the preceding paper~\cite{Ten} we obtained
$\lat(10)=336$, with equality only for the laminated lattice
$\Lambda_{10}$ up to similarity. In dimension eleven the denser of two familiar lattices has fewer
contacts. At squared minimum four,
the lattice $\kappa_{11}$ has Gram determinant 972 and 432 shortest
vectors, whereas $\Lambda_{11}$ has Gram determinant 1024 and
438 shortest vectors~\cite{CSlam,NS}. We show that the latter
number is optimal.

\begin{theorem}\label{th:main}
Assume the dimension-ten kissing bound and the Hermite bounds
specified below. Then
\[
                            \lat(11)=438.
\]
\end{theorem}

\paragraph{Earlier work.}
We use $\lat(10)\le336$ from~\cite[Theorem~1]{Ten} and the bounds
\begin{equation}\label{eq:hermite}
       \gamma_{10}\le\frac{4}{768^{1/10}},\qquad
       \gamma_{11}\le\frac{4}{972^{1/11}}
\end{equation}
of G\'eraud-Stewart and Naccache~\cite{GSN,G11}. We take the
underlying classification of perfect lattices of rank nine by
Dutour Sikiri\'c and van Woerden~\cite{DSW} and the computational
inputs specified in~\cite{GSN,G11,Ten} as given. We also obtain a
bound independent of these inputs.

\begin{theorem}\label{th:weak}
Every eleven-dimensional Euclidean lattice has at most 468 shortest
nonzero vectors.
\end{theorem}

\paragraph{Proof idea.}
Suppose that $L$ has at least 220 shortest lines. Two of them, with
representatives $x,y$, give two more vectors $x+y$ and $x-y$.
Two distinct pairs giving the same sum yield a relation on four
shortest lines. Regrouping the four lines in the
other two ways relates the multiplicities of three different sums.

We count these vectors with a weight depending on their length.
Poisson summation turns a lower bound on their total weight into
an upper bound on the determinant of $L$. To avoid overcounting, we group
the pairs by the class of $x+y$ modulo $2L$, which is independent
of the signs of $x$ and $y$. In the orthogonal case, high multiplicity forces
a copy of a root lattice $D_k$. Large root lattices can be treated
directly by projecting along them. For the remaining lattices we
prove that the number of classes giving a $D_4$ is at least $5/2$ times the number giving a $D_5$.

\section{Proof of the main results}\label{sec:main}

We write $\det L$ for the Gram determinant, the square of the
covolume. The minimum of $L$ is the \emph{squared} length of a
shortest nonzero vector. We scale $L$ to minimum two and write
$m=|\Min(L)|/2$. By a copy of a root lattice we mean an isometric
copy at this minimum. In particular
\[
   D_k=\{z\in\Z^k:\textstyle\sum_i z_i\in2\Z\}
\]
has $k(k-1)$ shortest lines, represented by $e_i\pm e_j$ for $i<j$.

A section $B=L\cap V$ spanning $V$ is primitive, so a basis of $B$
extends to a basis of $L$. Orthogonal projection along $V$ therefore
gives a lattice $P$ in $V^\perp$. The lifts of $p\in P$ form a
\emph{layer}. Their horizontal components lie in one coset of $B$.
For $p\ne0$, the number of shortest lifts of $p$ equals the number
of shortest lines projecting to the pair $\pm p$. We call this
number the multiplicity of the layer.

\begin{proposition}\label{pr:sections}
If $L$ contains $E_8$, then $m\le219$, and equality is attained.
If $L$ contains $D_6$ or $E_6$ but no $E_8$, then $m\le218$.
\end{proposition}

We prove the proposition by considering the following cases in order.
The second column counts lines, so that the kissing number is twice
the indicated bound.
\begin{center}
\begin{tabular}{l@{\qquad}c}
\hline
First root lattice present & Upper bound on $m$\\
\hline
$E_8$ & 219\\
$E_7$ & 218\\
$D_9$, $D_8$, $D_7$, respectively & 218, 218, 217\\
$D_6$ & 218\\
$E_6$ & 215\\
\hline
\end{tabular}
\end{center}
We give the exceptional cases $E_8,E_7$ in Section~\ref{sec:exceptional},
the checkerboard cases in Sections~\ref{sec:labels}--\ref{sec:d6layers}
and the $E_6$ case in Section~\ref{sec:E6}.

For each nonzero class $g\in L/2L$ let $k_g$ be the number of pairs
$\pm z$ in $g$ with $\sq{z}=4$. Write $X_k$ for the number of
classes with $k_g=k$. The following proposition is proved in
Section~\ref{sec:d5}.

\begin{proposition}\label{pr:ratio}
If $m\ge220$ and $L$ contains neither $D_6$ nor $E_6$, then
\[
                    k_g\le5\quad\text{for all }g,\qquad
                    X_4\ge\tfrac52X_5 .
\]
\end{proposition}

For the analytic part we use the reciprocal covolume
$\rho=(\det L)^{-1/2}$ and the minimum $d$ of the dual lattice
$L^*=\{v:\ip{v}{x}\in\Z\ \text{for all }x\in L\}$.

\begin{proposition}\label{pr:analytic}
Suppose $k_g\le5$ for all $g$ and $X_4\ge\tfrac52X_5$.
Then $m\le234$. If $m\ge220$, we also have
\[
   d\ge1.300\ \Longrightarrow\ \rho>1.4492,\qquad
   d\ge1.565\ \Longrightarrow\ \rho>1.4548 .
\]
\end{proposition}

Sections~\ref{sec:cost} and~\ref{sec:poisson} prove
Proposition~\ref{pr:analytic}. All three propositions are independent
of the earlier work assumed in Theorem~\ref{th:main}.

\par\medskip\noindent\textit{Proof of Theorem~\ref{th:weak}.}
If $m\ge235$, Proposition~\ref{pr:sections} excludes $D_6$ and
$E_6$. Proposition~\ref{pr:ratio} then allows us to apply
Proposition~\ref{pr:analytic}, giving $m\le234$, a contradiction.\qed
\par

\par\medskip\noindent\textit{Proof of Theorem~\ref{th:main}.}
Proposition~\ref{pr:sections} gives the lower bound. Suppose
$m\ge220$. As before, we may apply Proposition~\ref{pr:analytic}.
Let $v$ be a shortest vector of $L^*$, so $\sq{v}=d$.

We first show that $d>13/10$. Otherwise every shortest vector $x$
has $\ip{v}{x}\in\{0,\pm1\}$ by Cauchy--Schwarz and integrality.
The rank-ten section $L\cap v^\perp$ contains at most 168 of our
shortest lines by~\cite[Theorem~1]{Ten}. On each remaining line take
the representative $x$ with $\ip{v}{x}=1$. We obtain at least 52
vectors. Their projections $x-v/d$ have common squared norm $2-1/d$,
which is positive since the projections are distinct. After normalization
their mutual inner products are at most
\[
                   \frac{1-1/d}{2-1/d}\le\frac3{16}.
\]
The polynomial $(u-3/16)(u+19/46)^2$ is nonpositive on $[-1,3/16]$
and has nonnegative Gegenbauer coefficients in dimension ten.
Its value at one divided by its constant Gegenbauer coefficient is
$4225/83<51$. The spherical code bound recalled in
Section~\ref{sec:cost} gives a contradiction.

Proposition~\ref{pr:analytic} now gives $\rho>1.4492$. As $v$ is
primitive, consecutive layers parallel to $v^\perp$ have separation
$1/\sqrt d$. Hence $\det(L\cap v^\perp)=d\det L$. Since a lattice of
rank $n$ and minimum at least two has determinant at least
$(2/\gamma_n)^n$, the dimension-ten bound in~\eqref{eq:hermite} gives
\[
                    d\ge\tfrac34\rho^2>1.565 .
\]
A second application of Proposition~\ref{pr:analytic} gives
$\rho>1.4548$. But the dimension-eleven bound in~\eqref{eq:hermite}
gives $\rho^2\le2048/972<1.4548^2$. Thus $m\le219$.\qed
\par

Only the last two determinant comparisons use~\eqref{eq:hermite}
directly. Given the kissing bound in dimension ten, lower bounds
of $0.746$ and $0.473$ on the respective Gram determinants at
minimum two would already suffice.

\section{Counting sums of shortest vectors}\label{sec:cost}

For shortest vectors $x,y$ we have $\sq{x+y}+\sq{x-y}=8$. To use
this identity we need to know how many different
pairs give the same vector. We begin with a parity observation.

Let $S\subset L/2L$ consist of the classes of shortest lines.
It has size $m$ and omits zero. Indeed vectors on different lines in
one class have squared lengths summing to at least eight, by applying
the parallelogram identity to their half-sum and half-difference.
For a nonzero class $g$ let $k_g$ count the lines of squared length
four in it. These are mutually orthogonal by the same argument.
Their pairwise half-sums and half-differences are shortest, generating
a $D_{k_g}$ when $k_g\ge2$. Throughout the rest of
Sections~\ref{sec:cost} and~\ref{sec:poisson} we assume $k_g\le5$
for every $g$ and $X_4\ge\tfrac52X_5$.

\subsection{How often is a vector counted?}

Assign each unordered pair of shortest lines to the class of $x+y$,
where $x,y$ represent the lines. Set $t=|\langle x,y\rangle|/2$,
so $0\le t\le1/2$. Let $r$ be the number of pairs assigned to
the class. For $t>0$ orient the pair so $z=x+y$ is the shorter sum,
of squared length $4-4t$. It is the only line of squared length at
most four in its class. Thus $t$ is fixed, and the class lies in $S$
exactly for $t=1/2$. The long differences $x-y$ of squared length
$4+4t$ give distinct lines. Indeed, given $z$ and the line of $x-y$ one
recovers the unordered pair by taking half-sums and half-differences. For $t=0$ the pairs correspond bijectively
to two-element subsets of the $k=k_g$ lines, by taking sums and
differences in one direction and half-sums and half-differences
in the other. In particular $r=\binom{k}{2}$.

Let $f$ be a rapidly decreasing function of squared radius which
is nonnegative for $s\ge2$.
Beyond the shortest vectors, assign to each pair a weight $w$ so
that each additional line contributes its weight exactly once. Use
\[
 w=
 \begin{cases}
  2f(4)/(k-1)& t=0,\\
  f(4+4t)+f(4-4t)/r& 0<t<1/2,\\
  f(6)& t=1/2 .
 \end{cases}
\]
Indeed, for $t=0$ the $\binom{k}{2}$ pairs together contribute
$kf(4)$. For $0<t<1/2$ the $r$ pairs share a short sum and give
$r$ different long differences. At $t=1/2$ the short sum is itself
shortest. Summing over the disjoint classes and counting both signs gives
\begin{equation}\label{eq:mass}
       \sum_{x\in L} f(\sq{x})\ge f(0)+2mf(2)+2\sum w,
\end{equation}
where the last sum runs over unordered pairs of distinct shortest lines.

\paragraph{Local spherical codes.}
Write $P_j^{(n)}$ for the Gegenbauer polynomial in dimension $n$
normalized by $P_j^{(n)}(1)=1$. On any finite list of unit vectors,
the sum over ordered pairs of $P_j^{(n)}$ of their inner products
is nonnegative by the spherical harmonic addition formula~\cite{DGS}.
In particular, suppose a polynomial $A$ has nonnegative Gegenbauer
coefficients with constant coefficient $a>0$, and $A$ is nonpositive
on the inner products of distinct vectors in a list of size $N$.
Summing gives $aN^2\le N A(1)$ and hence $N\le A(1)/a$.

For $t>0$ the $r$ long differences lie in $z^\perp$. After normalization
their absolute inner products are at most $t/(1+t)\le1/3$, by the
half-sum argument. The polynomial $u^2(u^2-1/9)$ has nonnegative
Gegenbauer coefficients in dimension ten, constant term $1/72$ and
value $8/9$ at one. Summation gives $r\le64$.

\subsection{The three partitions of four lines}
For a set of four shortest lines admitting signed representatives
$x+y+z+w=0$, the signs are unique up to reversal by absence of a
proper vanishing subsum. The three partitions into pairs have
parameters $t,u,v$ with $t+u+v=1$, since the three inner products
with $x$ sum to $-2$ and are at least $-1$. Opposite pairs have
the same parameter and class. For $t>0$ any two pairs in one class
give a partition, because their short sums agree up to sign and
the pairs are disjoint by parity. Their normalized long differences
have absolute inner product $|u-v|/(1+t)$ by expansion. For $t=0$
two pairs give a partition exactly when their index sets share a
line of squared length four, so each pair has $2(k-2)$ partners.

We use this correspondence to distribute a weight among the three
partitions. The total must be nonnegative for each set of four
lines, but the weight of an individual partition may have either sign.

Take $F=\sum_{j=0}^3 a_{2j}P_{2j}^{(11)}$, with $a_{2j}\ge0$,
nonnegative $p,c,\lambda$, a real function $Z$ and nonnegative
functions $b_2,b_4$ vanishing at zero. Put $H=F+b_2+b_4$ and
\[
 W(t,u,v)=Z(t)-\sum_{j=2,4}b_j(t)
  P_j^{(10)}\left(\frac{u-v}{1+t}\right).
\]
Require $\sum_{\rm cyc}W(t,u,v)\ge0$ on $t+u+v=1$ in $[0,1/2]^3$.
For $2\le k\le5$, $1\le r\le64$ require also, with
$\delta_k=\mathbf{1}_{k=4}-\tfrac52\mathbf{1}_{k=5}$,
\begin{align*}
 F(0)+2(k-2)Z(0)+\lambda\delta_k/\tbinom{k}{2}
    &\le 2f(4)/(k-1)+p/\tbinom{k}{2},\\
 H(t)+(r-1)Z(t)&\le f(4+4t)+(f(4-4t)+p)/r
                         &&(0<t<1/2),\\
 H(1/2)+(r-1)Z(1/2)&\le f(6)+c/r .
\end{align*}
\begin{lemma}\label{lem:charge}
Under these conditions the weights in~\eqref{eq:mass} satisfy
\begin{equation}\label{eq:charge}
       2\sum w\ge m^2a_0-mF(1)-2p(2047-m)-2cm .
\end{equation}
\end{lemma}
\begin{proof}
Start with the sum of $F(t)$ over the unordered pairs. Add twice $W$ per partition
and $\lambda\delta_k$ per occupied orthogonal class. The total change
is nonnegative by the cyclic condition and the assumption $X_4-\tfrac52X_5\ge0$.
Within a class of positive parameter, positivity on the $r$ long
directions bounds the sum of $-P_j^{(10)}$ over ordered distinct
directions by $r$. Thus the modified sum in this class is at most
$r(H(t)+(r-1)Z(t))$. At zero the partner count gives the first
left side times $\binom{k}{2}$. There are at most $2047-m$
classes outside $S$ that can receive a pair and at most $m$ in $S$.
Thus the modified sum is at most
$\sum w+p(2047-m)+cm$. On the other hand, positivity for the even
polynomial $F$ on one unit representative per line gives
$2\sum F(t)\ge m^2a_0-mF(1)$. Combining the bounds gives
\eqref{eq:charge}.\qed
\end{proof}

\section{Poisson summation}\label{sec:poisson}

We prove Proposition~\ref{pr:analytic}. The sum on the left of
\eqref{eq:mass} is a sum over all lattice vectors. This is where
counting the long differences as well as the short sums is useful.
We can now apply Poisson summation with a radial function which is
nonnegative at every squared length that we have omitted.

\paragraph{The radial functions.}
Use the Fourier transform with kernel $e^{-2\pi i\langle x,y\rangle}$,
and write $\widehat f$ also as a function of squared radius.
Using generalized Laguerre polynomials, take
\[
 f(s)=e^{-\pi s}P(\pi s),\quad
 \widehat f(s)=e^{-\pi s}R(\pi s),\qquad
 \begin{pmatrix}P(u)\\R(u)\end{pmatrix}
 =\sum_{j=0}^J c_j\begin{pmatrix}1\\(-1)^j\end{pmatrix}
 L_j^{(9/2)}(2u).
\]
Indeed the generating series of the radial basis functions is
$(1-z)^{-11/2}\exp(-\pi s(1+z)/(1-z))$. Fourier transformation
of this Gaussian replaces $z$ by $-z$. For a lower bound $d_0$
on $d$ require $P(u)\ge0$ for $u\ge2\pi$ and $R(u)\le0$ for
$u\ge\pi d_0$. Poisson summation, \eqref{eq:mass} and \eqref{eq:charge} give
\begin{align}
 \rho R(0)&\ge \rho\sum_{y\in L^*}\widehat f(\|y\|^2)
 =\sum_{x\in L} f(\|x\|^2)\ge Q(m),\label{eq:q}\\
 Q(m)&=f(0)-4094p+m\bigl(ma_0+2f(2)-F(1)+2p-2c\bigr).\notag
\end{align}

\paragraph{Certified inequalities.}
In each row of the table we choose new coefficients for $P,R$ and
for the weights of Section~\ref{sec:cost}. The parameter $J$ is the
degree in the Laguerre expansion and $N$ is the initial number of
intervals in the verification below.
The checks include $Q'(m_0)>0$, so $Q$ is increasing for $m\ge m_0$.
\begin{center}
\begin{tabular}{crcccl}
\hline
Row & $m_0$ & $d_0$ & $J$ & $N$ & Verified inequality\\
\hline
A &235 & $0$ &23 &24 & $R(0)<0$, $Q(235)>234$\\
B &220 & $1.300$ &23 &20 & $R(0)>0$, $Q(220)/R(0)>1.4492$\\
C &220 & $1.565$ &21 &28 & $R(0)>0$, $Q(220)/R(0)>1.4548$\\
\hline
\end{tabular}
\end{center}
In row A the Fourier transform is negative on the entire ray,
including the origin. If $m\ge235$, then~\eqref{eq:q} would give
$0>\rho R(0)\ge Q(m)\ge Q(235)>234$. Thus $m\le234$ without any
restriction on the dual minimum. In rows B and C, when the dual
minimum is at least the indicated $d_0$ and $m\ge220$, division
by $R(0)>0$ gives the respective lower bounds on $\rho$.
This proves Proposition~\ref{pr:analytic}.\qed

\paragraph{Reproducing the certificates.}
Each row in \texttt{anc/certificates.json} starts with the eight
parameters $m_0,5,2.5,d_0,J,5,N,1$, followed by a list of integers.
After division by $10^{13}$ the first eleven entries of the list are
\[
 a_0,a_2,a_4,a_6,c,Z(0),Z(1/2),b_2(1/2),b_4(1/2),p,\lambda.
\]
The next three blocks of six are Legendre coefficients in $4t-1$
for $Z(t),b_2(t)/(1+t)^2,b_4(t)/(1+t)^4$ on $0<t<1/2$.
The remaining $J+1$ entries are $c_0,\ldots,c_J$.
The endpoint values are separate from the polynomial pieces.

The script \texttt{anc/verify.py} checks the angular conditions with
rational Bernstein coefficients. For the cyclic sum with three
interior parameters, symmetry reduces the domain to the triangle
with vertices $(0,1/2,1/2),(1/4,1/4,1/2),(1/3,1/3,1/3)$.
Two midpoint subdivisions give sixteen triangles. The expression
has degree at most nine after cancellation. For one contact the
remaining argument runs from zero to $1/4$ by symmetry, and the
vertex with two contacts is checked separately. For radial tests
the script uses 256-bit Arb intervals. It proves the signs on each
ray by translating to its endpoint, substituting $x/(1-x)$ and
clearing the positive denominator, with bisection. The sign of a polynomial on
an interval or triangle follows when its Bernstein coefficients all
have that sign, since the basis functions are nonnegative and sum
to one. On each of
$N$ equal pieces of $0\le2t\le1$, and subdivisions when necessary,
the degree-seven Taylor polynomial for each exponential about the
left endpoint gives a lower bound since the eighth derivative is
positive. Multiplication by $P$ preserves it. Checking all Bernstein
coefficients after multiplication by $r$ proves the inequalities
for every $1\le r\le64$. The checks use only the supplied coefficients and do not require
the optimization software used to find them.

\section{Sections of types \texorpdfstring{$E_8$ and $E_7$}{E8 and E7}}\label{sec:exceptional}

In both cases we count shortest lines by projecting along a root
lattice $B$. We write $P$ for the projected lattice and $h_p=\sq{p}$
for the squared length of $p\in P$. We count $p$ and $-p$ together,
taking the shortest lifts over one of the two signs.

\subsection{The construction with 438 shortest vectors}

\begin{lemma}\label{lem:eight}
A rank-eleven lattice $L$ of minimum two containing $E_8$ has at most
219 shortest lines. Equality holds precisely for the lattice
in~\eqref{eq:laminated} up to isometry.
\end{lemma}
\begin{proof}
Take $B=E_8=D_8\cup(\one/2+D_8)$ with $\one=(1,\ldots,1)$. Its 120 shortest lines come from
the 56 root lines of $D_8$ and 64 lines of half-integer vectors.
Every point of $\R^8$ has distance at most one to $B$.
Indeed, for the distances $u_i$ of its coordinates to the integers
put $U=\sum_i u_i$ and $M=\max_i u_i$. Rounding and correcting parity
at a maximal position gives squared distance to $D_8$ at most
\[
 \sum_i u_i^2+1-2M\le1+M(U-2).
\]
If $U>2$, use the other coset, where the corresponding sum is $4-U$.
Thus $B$ is primitive, since an extra coset in its span would violate
the minimum. The rank-three lattice $P$ has minimum at least one.

For $1\le h_p<2$ the horizontal parts of the shortest lifts have
squared norm $2-h_p$ and distinct ones have squared distance at least
two. If $h_p>1$, their pairwise inner products are strictly negative, so there
are at most nine. Indeed an affine dependence would give two disjoint
convex combinations with the same value and negative inner product.
For $h_p=1$ the inner products are nonpositive. If there are $N$
horizontal parts with Gram entries $t_{ij}$, then
\[
 N^2/8\le\sum_{i,j} t_{ij}^2\le
 \sum_{i,j}(t_{ij}^2+t_{ij})\le2N
\]
by the trace and rank inequality and the nonnegativity of the squared
norm of their sum. Thus $N\le16$, with equality only for eight
orthogonal antipodal pairs, since every off-diagonal entry must then
be zero or $-1$.

The zero class of $P/2P$ contributes nothing outside $B$.
For $p\ne\pm q$ in the same class we have $h_p+h_q\ge4$ by
considering $(p\pm q)/2$. Hence a class containing a pair with $h_p<2$
has no other contributing pair. Otherwise its contributing pairs
have $h_p=2$, are mutually orthogonal and give one line each.
If at most five classes contain a unit vector, we obtain
$m\le120+5\cdot16+2\cdot9=218$.

Choose six distinct nonzero classes containing unit vectors and let
$t$ be the remaining nonzero class. Choose a basis of $P/2P$ whose sum is
$t$, and let $e,f,g$ be unit representatives. These form a basis of
$P$. Indeed the lattice they span has covolume at most one, whereas
$P$ has covolume at least $\pi/6>1/2$ by disjoint balls of radius
$1/2$. For any two of them, say $e,f$, the class of $e+f$ contains
a unit vector. Each representative other than this unit pair has
squared norm at least three. As $\sq{e+f}+\sq{e-f}=4$, one of the
two has squared norm one. The three off-diagonal Gram entries thus
have absolute value $1/2$. Their product is positive by nonsingularity,
so choose signs to make them all positive. Now
\[
 \sq{ie+jf+kg}=\tfrac12\bigl(i^2+j^2+k^2+(i+j+k)^2\bigr).
\]
The class $t$ has all three coefficients odd. Its only pairs of
squared norm at most two are represented by $e+f-g,e-f+g,-e+f+g$,
all of squared norm two. Hence $m\le120+6\cdot16+3=219$.

\paragraph{Equality.}
All six unit pairs must give sixteen lifts each. Choose coordinates
along the eight axes of the horizontal parts over $e$, making these
parts $\pm e_i$. Their differences generate $D_8$, of index two in
$B$ by determinants. The extra coset belongs to $D_8^*$ by integrality
and cannot be odd-sum integral by evenness. Thus, after a possible
sign change, $B$ again has the standard form above.

Set $a=e_1$ and choose a horizontal part $b$ over $f$.
Since $f$ and $f-e$ are unit vectors, $b$ has distance one to
both $B$ and $a+B$. Their union is $\Z^8\cup(\one/2+\Z^8)$.
Hence for $u_i=\dd(b_i,\Z)$ we have
\[
  2\le\sum_{i=1}^8\bigl(u_i^2+(1/2-u_i)^2\bigr)\le2.
\]
Exactly four $u_i$ equal $1/2$ and the others vanish. By a permutation
and, if needed, changing the signs of one integral and one half-integral
coordinate, we may take $b=(1,1,1,1,0,0,0,0)/2$ modulo $B$.
These operations preserve $B$ and $a+B$. Since $e+f-g$ has a lift
with horizontal part zero, the coset over $g$ is $a+b+B$.
We obtain the following model of the laminated lattice
$\Lambda_{11}$~\cite{CSlam,NS},
\begin{equation}\label{eq:laminated}
 (B\times\{0\})+\Z(a,e)+\Z(b,f)+\Z(a+b,g),
 \qquad
 \operatorname{Gram}(e,f,g)=
 \begin{pmatrix}1&1/2&1/2\\1/2&1&1/2\\1/2&1/2&1\end{pmatrix}.
\end{equation}
Conversely $2a,2b\in B$, so the three nontrivial offsets $a,b,a+b$
each occur twice on the six unit pairs. Each has squared distance one
to $B$ with sixteen nearest points. For $a$ the differences are
$\pm e_i$, and for $b,a+b$ each grid gives eight choices after
imposing parity on four ties. The three pairs of squared norm two
have zero offset. This proves that the lattice has minimum two and
$240+12\cdot16+6=438$ shortest vectors.\qed
\end{proof}

\paragraph{Verification.}
The integer calculation in \texttt{anc/witness.py} enumerates all
nonzero vectors of squared length at most two in~\eqref{eq:laminated}.
In the projection each coefficient lies between $-2$ and $2$ by
the norm formula above. For each triple of coefficients, the script
enumerates the doubled horizontal coordinates in the remaining
squared-radius budget. It finds 240, 192 and 6 shortest vectors
at projected squared lengths zero, one and two, respectively.

\subsection{Projecting along \texorpdfstring{$E_7$}{E7}}

We now assume $L$ contains $E_7$ but no $E_8$. Use the model
\[
 B=E_7=(D_6\oplus\sqrt2\Z)+\Z(s,1/\sqrt2),
 \qquad s=(1/2,\ldots,1/2),\qquad \eta=(e_1,1/\sqrt2).
\]
This is an even lattice of Gram determinant two. Its 63 shortest
lines consist of 30 from $D_6$, the line of $\alpha=(0,\sqrt2)$
and 32 lines with representatives $(s',1/\sqrt2)$ for even sign
changes $s'$ of $s$. We have $\eta\in B^*$ and $2\eta\in B$.

\begin{lemma}\label{lem:seven-distance}
The copy of $B$ is primitive and the minimum of $P$ exceeds $1/2$.
For independent $p,q\in P$ we have $h_p+h_q>3/2$. If in addition
$p\equiv q\bmod 2P$, then $h_p+h_q>3$.
\end{lemma}
\begin{proof}
For $z=(x,\sqrt2 t)$ put $D=\dd(z,B)^2$ and $D'=\dd(z,\eta+B)^2$.
Translating by $B$ and reflecting the last coordinate, we may take
$0\le t\le1/2$. Write $u_i=\dd(x_i,\Z)$, $U=\sum_i u_i$,
$M=\max_i u_i$, $N=1/2-\min_i u_i$, and $T=1/2-t$.
As for $E_8$, rounding gives
\[
 D\le\min\{1+M(U-2)+2t^2,\ 1+N(1-U)+2T^2\}.
\]
Thus $D\le3/2$, using the first term for $U\le3/2$ and the second
otherwise. Equality requires $x$ odd-sum integral with $t=1/2$,
or $x-s$ odd-sum integral with $t=0$. Both give the coset $\eta+B$,
whose squared distance is indeed $3/2$.

This proves primitivity and $h_p\ge1/2$ for $p\ne0$. At equality
we could lift $p$ with horizontal part $\eta$. Choose orthonormal coordinates in the last plane so $(\sqrt2,0)$ and $(0,1/\sqrt2)$ become $(1,1)$ and
$(1/2,-1/2)$. The lift then has coordinates $(e_1,1,0)$, generating
$D_8$ together with $D_6$ and $(0,1,1)$. The generator
$(s,1/2,1/2)$ completes $E_8$, a contradiction.

We next show that $D\ge1$ implies $D+D'\le3/2$. On the integer
grid the parity requirements of the two cosets are opposite.
Adding their squared distances using this grid gives
\[
 D+D'\le 2\sum_i u_i^2+1-2M+2t^2+2T^2
       \le3/2+2M(U-1)-4tT.
\]
Using the half-integer grid instead replaces $M(U-1)$ by $N(2-U)$.
For $1<U<2$, the earlier bound and $D\ge1$ give
$M(2-U)\le2t^2$ and $N(U-1)\le2T^2$. Multiplying shows that at
least one of $M(U-1),N(2-U)$ is at most $2tT$, as also holds
outside this interval.

For any $v\in\R^7$ there is a $z\in\eta+B$ with $\sq{z}=3/2$
and $\ip{z}{v}\ge\norm{v}/\sqrt2$. Indeed these vectors include
$(\pm e_i,\pm1/\sqrt2)$ with independent signs and
$(\pm1/2,\ldots,\pm1/2,0)$ with an odd number of minus signs.
Let $A,a,S$ denote the maximum, minimum and sum of the absolute
values of the first six coordinates of $v$, and $y=|v_7|$. The largest scalar
product is at least $\max(A+y/\sqrt2,S/2-a)$. For nonzero $v$ scale
this last expression to one. Using $w^2\le(A+a)w-Aa$ on $[a,A]$ gives
\[
 \sq{v}\le(A+a)(2+2a)-6Aa+2(1-A)^2
 =2+2(A-a)(A-a-1)\le2 .
\]

If $h_p<1$ for $p\ne0$, its horizontal coset has $D\ge2-h_p>1$,
so we can lift $p$ with horizontal part $\eta+v$ where
$r=\norm{v}\le1/\sqrt2$ by the bound on $D'$. The scalar product
estimate gives $2-h_p\le3/2-\sqrt2 r+r^2$. Thus
\[
 \sqrt2 r\le a_p=1-\sqrt{2-2h_p},\qquad
 h_p=F(a_p),\qquad F(a)=1/2+a-a^2/2 .
\]
For independent $p,q$ with $h_p,h_q<1$ write their horizontal
parts as $\eta+v,\eta+w$. Then $p\pm q$ lift with $v\pm w$.
Averaging gives
$2\le h_p+h_q+\sq{v}+\sq{w}\le1+a_p+a_q$.
Hence $h_p+h_q\ge F(a_p)+F(1-a_p)=3/2+a_p(1-a_p)>3/2$.
The strict inequality also holds if either squared length is at
least one. For equal parities apply it to $(p+q)/2,(p-q)/2$.\qed
\end{proof}

\subsection{Counting lifts over the fifteen classes}

The zero class of $P/2P$ contributes nothing outside $B$. Every
nonzero projection of squared norm at most two is primitive, so two
distinct projected pairs are independent. In counting contributions
we consider only pairs with a shortest lift.

\begin{lemma}\label{lem:seven-classes}
Every nonzero class of $P/2P$ contributes at most eight shortest
lines, unless it contains a single contributing pair $\pm p$ with
twelve shortest lifts over $p$. In this case $h_p\le1$ and the
horizontal coset is $\eta+u r+B$ for a root $r$ and $0<u\le1/2$.
\end{lemma}
\begin{proof}
On $B/2B$ put $Q(b)=\|b\|^2/2\bmod 2$. Its polar form is the
ordinary inner product modulo two. The class $\delta=2\eta\bmod 2B$
is in its radical with $Q(\delta)=1$, so translation by $\delta$
interchanges the two values of $Q$. The 63 root lines have distinct
classes of value one by the half-sum argument. None equals $\delta$,
since every root pairs oddly with another root. In fact root reflections
act transitively on the roots and preserve $\eta+B$ because roots of inner
product one are interchanged by reflecting in their difference,
opposite signs are interchangeable, and each $D_6$ root has absolute
product one with some spinor root, which also pairs to absolute value
one with the vertical root $\alpha=(0,\sqrt2)$.

Thus every nonzero class of value zero is $\delta+r$ for some root
$r$. Up to a root symmetry it is $\delta+\alpha$, represented by
$2(e_1,0)$. Its representatives of squared length four are precisely
$\pm2(e_i,0)$, since the nearest points of $(e_1,0)+B$ are exactly
$\pm(e_i,0)$.

In a contributing layer over $p$, the horizontal parts of shortest
lifts have squared radius $2-h_p<3/2$. Their pairwise squared distances are two or four by
evenness. If all distances squared are two, the regular simplex bound
gives at most eight lifts. Otherwise a difference of squared norm four
belongs to the nonzero class just described, after a symmetry. Replacing
the opposite pair about its midpoint by any of the six pairs in the same
class preserves the sum of squared lengths and gives lattice lifts, so
all are shortest. Their midpoint is perpendicular to the six axes.
Thus the horizontal coset is $(e_1,0)+\lambda\alpha+B$, where
$1+2\lambda^2=2-h_p<3/2$. As $|\lambda|<1/2$, the spinor part has
squared distance at least $3/2+2(1/2-|\lambda|)^2>1+2\lambda^2$.
There are exactly twelve lifts. In the original coordinates their
coset has the form $\eta+u r+B$ with $r$ a root and
$u=1/2-|\lambda|\in(0,1/2]$. Thus $h_p=1-2(1/2-u)^2\le1$.
By Lemma~\ref{lem:seven-distance} the class of $p$ contains no other
contributing pair.

\paragraph{Classes with several contributing pairs.}
It remains to consider a class with at least two projected pairs.
All squared lengths exceed one, and all but at most one exceed
$3/2$. Any layer with $h_p>3/2$ is a singleton by the triangle inequality.
Take one orientation of each projected pair. Each shortest lift $l$
has a label $c_l\in B/2B$ obtained by writing $l=l_0+2w+(b_l,0)$
with $c_l=b_l\bmod 2B$ for $w\in L$ and a fixed lift $l_0$ in this class. This is possible
and well-defined by primitivity. All labels are distinct by parity
in $L$. Within a layer, differences of labels have $Q=1$ because
all squared distances are two.

Across layers labels cannot differ by a root class, since then
the shorter signed sum of the lifts, of squared norm at most four,
would agree modulo $2L$ with a root. Distinct lines in the same
class have squared lengths summing to at least eight, so that sum
would be horizontal, impossible. With three or more layers no two
labels across layers can differ by $\delta$ either, since their differences
to a third layer would have opposite $Q$ values and neither could
be $\delta$.

In the two-layer case we only need to exclude a total of nine.
Then the larger layer has eight lifts. For one of its horizontal parts
$x$ the simplex bound gives $\|x\|^2\ge7/8$. If its lift $l$
and the singleton $l'$ have labels differing by $\delta$, both
$(l\pm l')/2+(z,0)$ belong to $L$ for any $z\in\eta+B$.
Their projections are nonzero. Taking $z\cdot x\le-\|x\|/\sqrt2$
as in Lemma~\ref{lem:seven-distance}, the mean squared length is
$1+3/2+z\cdot x<2$, a contradiction.

We can now assume that differences across layers have $Q=0$.
Translate all labels by a singleton label, making it zero.
All labels have $Q=0$ and are still distinct modulo $\langle\delta\rangle$.
Work in the six-dimensional symplectic quotient by this radical
of size two. Indeed the Gram determinant is two, so the Gram matrix
has exactly one even invariant factor.
The labels of distinct singletons pair to zero. If all layers are
singletons, their totally isotropic span has dimension at most three,
giving at most eight labels. Otherwise the $k\ge2$ labels of the
nonsingleton layer have polar Gram matrix with zeros on the diagonal
and ones elsewhere, of rank $2\lfloor k/2\rfloor$. They therefore
span a space containing a nondegenerate subspace of that dimension.
The singleton labels span a totally isotropic subspace in its
orthogonal complement, giving at most $2^{3-\lfloor k/2\rfloor}$
singletons. Thus $k\le7$ and the total is at most eight.\qed
\end{proof}

\begin{lemma}\label{lem:seven}
A rank-eleven lattice of minimum two containing $E_7$ but no $E_8$
has at most 218 shortest lines.
\end{lemma}
\begin{proof}
Call the classes contributing twelve lines large.
With at most eight large classes there are at most
$63+8\cdot12+7\cdot8=215$ shortest lines. Hence suppose there are
at least nine. Every large class lies in a triple of large classes
summing to zero, since the fourteen other nonzero classes form seven
pairs under translation by the given class.

Let $p,q,r$ be the corresponding projected representatives with
squared lengths at most one. Among the four signed half-sums
$(p\pm q\pm r)/2\in P$, at least one must vanish. Otherwise
their squared lengths sum to at most three, hence each is below
$3/2$ since the other three exceed $1/2$. They are distinct up
to sign, because equality would force a vanishing summand or
two equal projected pairs. They are therefore pairwise independent
by primitivity. Splitting them into two pairs and applying
Lemma~\ref{lem:seven-distance} gives a total strictly above three,
a contradiction.
Choose signs so that $p+q+r=0$.

Write their horizontal cosets as $\eta+u_i r_i+B$ with signed roots
$r_i$ and $0<u_i\le1/2$. The relation implies
$\sum_i u_i r_i\in\eta+B$. Independently choose $X_i\in\{0,1\}$
with mean $u_i$. Since the minimum squared norm of $\eta+B$ is $3/2$
by its coordinate model,
\[
 3/2\le\mathbb E\left\|\sum_{i=1}^3(u_i-X_i)r_i\right\|^2
       =2\sum_{i=1}^3u_i(1-u_i)\le3/2.
\]
Thus every $u_i=1/2$. All large classes therefore have unit
representatives, and their horizontal cosets have order two.

\paragraph{Generation by unit projections.}
Choose two classes of one such triple and extend them to a basis of
$P/2P$ from the large classes, which span since there are at least
nine. The four unit representatives span a sublattice of odd index,
of covolume at most $\sqrt3/2$ because the first pair has inner
product $-1/2$. We show this index is one.

Write $\ell_1,\ell_2$ for the first two successive minima of $P$,
expressed as lengths.
Then $\ell_1\ell_2^3\ge1/\sqrt2$. If $\ell_1=1$ this is immediate.
Otherwise $\ell_1^2=F(a)$ and $\ell_2^2\ge F(1-a)$ by the
proof of Lemma~\ref{lem:seven-distance}. For $a\ge1/2$ use $\ell_2^2\ge\ell_1^2\ge7/8$.
For $0\le a\le1/2$ the function $F(a)F(1-a)^3$ is log-concave
and at both endpoints is at least $1/2$.

Stretch the shortest direction by $\ell_2/\ell_1$. The resulting
lattice has minimum at least $\ell_2^2$. A rank-four lattice of
minimum one has covolume at least $\pi^2/24$. Indeed the function
$\max(1-2\|x\|^2,0)$ sums to at most one over each translate,
since for the $n$ points $x_i$ in its support we have
$n\sum_i\|x_i\|^2\ge\sum_{i<j}\|x_i-x_j\|^2\ge\binom n2$.
Integrating over a fundamental region gives the asserted bound.
Hence
\[
 \operatorname{covol}(P)\ge (\pi^2/24)\ell_1\ell_2^3
 \ge\pi^2/(24\sqrt2)>\sqrt3/6,
\]
which excludes index three or larger.

\paragraph{Counting and excluding equality.}
The basis just constructed has offsets of order two, so all
horizontal cosets have order dividing two. We get a linear map
$\phi:P/2P\to B/2B$ by doubling a horizontal representative.
Large classes have nonzero images of value $Q=0$.
The image cannot contain $\delta$, since then translation by a
preimage would interchange the two values of $Q\circ\phi$,
leaving at most eight classes of value zero.

Thus all horizontal cosets have squared distance at most one
by the parity classification. Indeed image zero gives distance
zero, a root class gives squared distance $1/2$ with two choices,
and any nonzero class of value zero gives squared distance one
with twelve choices. Hence $P$ has minimum one. Its unit pairs
correspond exactly to the large classes. There are at most twelve
such pairs by the polynomial $t^2(t^2-1/4)$ in dimension four.
For completeness, on $N$ unit representatives $x_i$ the sum of
this polynomial over ordered Gram entries is at least $N^2/16$
since the trace and rank inequality for $x_i$ and
$x_i x_i^{\mathsf T}-I/4$ in dimensions four and nine gives
\[
  \sum_{i,j}t_{ij}^2\ge N^2/4,\qquad
  \sum_{i,j}(t_{ij}^2-1/4)^2\ge N^2/16,
  \qquad t_{ij}=\ip{x_i}{x_j}.
\]
Only diagonal terms contribute positively, giving $N\le12$.

In each nonlarge class a root image permits only projections of
squared length $3/2$ with two lifts, and at most one pair by
parity in $P$. Image zero permits only squared length two, with
at most four pairs by orthogonality. Consequently
$m\le63+12\cdot12+3\cdot4=219$.

Equality requires twelve large classes and all three remaining
nonzero classes in the kernel of $\phi$. The image has dimension
two and its three nonzero values each occur on four unit pairs.
Take the first image to be the class of $2(e_1,0)$ after a root
symmetry. The four corresponding unit representatives in $P$
are mutually orthogonal since their sums and differences have pure
lifts, so both squared norms are at least two. Together with
$D_6$ the lifts generate $D_{10}$ on these ten axes, since each
unit projection lifts with horizontal part $(e_1,0)$.

A unit projection for another nonzero image has all four coordinates
of absolute value $1/2$ on the new axes, by the minimum of $P$.
Its image has the form $\delta+r$ with $r$ a root orthogonal to
$\alpha$ because the polar product with $\delta+\alpha$ is zero and
$r\ne\pm\alpha$. Thus $r$ is a $D_6$ root. Its horizontal coset
$\eta+r/2+B$ has a representative supported on four of the first
six axes with all four entries $\pm1/2$. Indeed subtract the spinor
generator $(s,1/\sqrt2)$ and round modulo $D_6$, using the four ties
to enforce parity. The resulting lift has eight half-integral
entries and no other nonzero coordinates. It generates $E_8$
with the $D_8$ on those eight axes, a contradiction. Thus without
$E_8$ the bound is at most 218 lines.\qed
\end{proof}

\section{Rounding and binary labels}\label{sec:labels}

We now assume that $L$ contains no $E_7$. We shall count shortest
lines by projecting orthogonally to the complement of a copy of
$D_j$, for $6\le j\le9$. We use $P$ for the projected lattice,
$h_p=\|p\|^2$ for the squared length of $p\in P$, and $f_p$ for the
number of shortest lifts $(x,p)\in L$. We count $f_p$ once for each
pair $\pm p$ with $p\ne0$. For $h_p>1$ we have
$f_p\le1/(h_p-1)$. Indeed the $f_p$ horizontal parts have squared
norm $2-h_p$ and pairwise squared distances at least two. Summing
these distances gives $f_p(f_p-1)\le f_p^2(2-h_p)$.

\paragraph{Rounding.}
For $x\in\R^j$ set $u_i=\operatorname{dist}(x_i,\Z)$,
$U=\sum_i u_i$ and $M=\max_i u_i$. Rounding and correcting parity
at a position of largest error if necessary gives
\begin{equation}\label{eq:round11}
 \operatorname{dist}(x,D_j)^2\le 1+\sum_i u_i^2-2M\le1+M(U-2).
\end{equation}
If $r\ge1$ coordinates are half-integral, there are $2^{r-1}$
nearest points, since exactly half the choices of rounding have
the required parity. Otherwise there is one nearest point if rounding
gives even sum. For odd sum one may correct any position attaining
$M$, with a unique choice of direction unless $M=0$. The odd-sum
integral coset has $2j$ nearest points. If it gives a shortest lift
then $h_p=1$ and adjoining this lift to $D_j$ gives $D_{j+1}$.

No shortest lift can have six or more half-integral coordinates.
The entries on six such axes would be $\pm1/2$ by rounding, leaving
a perpendicular component of squared length $1/2$. This gives the
model of $E_7$ from the preceding section, after sign changes.
For $6\le j\le8$, \eqref{eq:round11} gives a squared covering radius
at most $j/4$, with equality only if all coordinates are half-integral.
Thus $D_j$ is primitive, since an extra coset in its span would
require $j=8$ and yield a shortest lift of this forbidden type.
For $p\ne0$ we have $h_p>2-j/4$ by the same reasoning.

Write $x=s+v$ with $s$ a nearest tuple of half-integers.
If $p\ne0$, $h_p<1$ and $(x,p)\in L$, then
$2-h_p\le1+M(U-2)$, so $U\ge4-2h_p$. In particular
\begin{equation}\label{eq:half11}
 \|v\|_1=j/2-U\le j/2-4+2h_p,\qquad
 \|v\|^2\le\|v\|_1/2 .
\end{equation}
An odd-sum integer tuple plus a residual $w$ reduces modulo $D_j$
to squared norm at most $1+\|w\|^2-2\|w\|_\infty$, by adding a
suitable signed coordinate vector to $w$. This is at most one if
$\|w\|_1\le2$, strictly so when $0<\|w\|_1<2$.

\begin{lemma}\label{lem:short11}
Let $j=7$ or $8$ and suppose $L$ contains no $D_{j+1}$.
Then $h_p>1/4$ for $p\ne0$. At most one pair $\pm p$ has
$0<h_p\le1/2$, and the zero class in $P/2P$ contributes at most
$j$ shortest lines outside $D_j$.
\end{lemma}
\begin{proof}
For $j=7$ the strict bound was proved above. For $j=8$ take
$0<h_p\le1/2$. In \eqref{eq:half11} we have $\|v\|_1<2h_p$.
Equality would force equality throughout \eqref{eq:round11},
with $M=1/2$ and every $u_i$ equal to zero or $1/2$.
There would then be a shortest lift with at least six half-integral
coordinates. Since $2s\in D_8$, we obtain
$2\le4\|v\|^2+4h_p<8h_p$.

Suppose two distinct pairs satisfy $h_p,h_q\le1/2$, with horizontal
parts $s+v,t+w$. The squared lengths of $p+q,p-q$ sum to at most
two. For $j=7$ one of $s\pm t$ is odd-sum and the other even-sum,
and $\|v\|_1+\|w\|_1\le1$. Both horizontal sums therefore reduce to
squared norm at most one. This requires both projected lengths to
be one and the odd-sum residual to vanish, giving $D_8$.

For $j=8$ we have $\|v\|_1+\|w\|_1<2$. If both integer tuples are
even-sum, lifting $p\pm q$ using $v\pm w$ gives a total squared
length at most $2+2(\|v\|^2+\|w\|^2)<4$. Otherwise both tuples
are odd-sum and the same argument as for $j=7$ gives $D_9$.
Finally a nonzero projection in $2P$ admitting a shortest lift
must be $\pm2p$ for the unique possible short pair. Since
$h_{2p}>1$, a shortest lift has at most three half-integral
coordinates, so rounding gives $f_{2p}\le j$.\qed
\end{proof}

\subsection{Binary labels}

Let $6\le j\le8$ and suppose $D_{j+1}$ is absent. In a fixed nonzero
class of $P/2P$ take one shortest lift $(x_i,p_i)$ for each contributing
pair $\pm p_i$. If $x_i\ne0$, subtract from $x_i$ a signed coordinate
vector along a largest absolute entry, with matching sign. Write
$a_i$ for the result. Comparing with the roots of $D_j$ gives
$|x_{i,k}|+|x_{i,\ell}|\le1$ for $k\ne\ell$. The unit coordinate case
is excluded by the absence of $D_{j+1}$, so
\[
 R_i=\|a_i\|_\infty=1-\|x_i\|_\infty\in(0,1),\qquad
 v_i=(a_i,p_i),\qquad \|v_i\|^2=1+2R_i.
\]
Let $s_i$ count the \emph{maximal positions}, those where
$|a_{i,k}|=R_i$. By rounding,
\[
 f_{p_i}=
 \begin{cases}
 s_i & R_i<1/2,\\
 2^{s_i-1} & R_i=1/2,\\
 1 & R_i>1/2 .
 \end{cases}
\]
For $x_i=0$ put $a_i=0$ and $v_i=(0,p_i)$, so
$\|v_i\|^2=2$ and $f_{p_i}=1$.

Fix a lattice lift $w$ of one projection in the class. By primitivity
of $D_j$ we can write
$v_i=w+2\ell_i+(b_i,0)$ with $\ell_i\in L$ and $b_i\in\Z^j$.
The \emph{label} $b_i\bmod2$ has odd weight for $x_i\ne0$ and even
weight for $x_i=0$. In the following lemma $B$ denotes the set of
positions where two labels differ and $r=|B|$.

\begin{lemma}\label{lem:binary11}
Distinct projected pairs have labels at distance at least four.
At distance four no maximal position of an odd label lies in $B$.
At distance five at most one does. For $r\ge6$ and the first label
odd, the quantity
\[
 D=\sum_{\ell\in B} c_\ell-2\min_{\ell\in B}c_\ell,
 \qquad c_\ell=\max(|a_{i,\ell}|,|a_{k,\ell}|)
\]
satisfies
\[
 D\le
 \begin{cases}
 R_i+R_k & r=6,\\
 1+R_i & r=7,\\
 1+R_i+R_k & r=8 .
 \end{cases}
\]
\end{lemma}
\begin{proof}
For either sign we can correct $(v_i\pm v_k)/2$ to a vector of
$L$ by adding a horizontal element of $-(b_i\pm b_k)/2+D_j$.
The two projections are nonzero. When $r=0$ both corrections
are integral. For two odd labels the corrections have opposite
parities, so choosing the sign of a unit correction favorably
gives total squared norm at most $2+R_i+R_k<4$. For two even
labels equality with four requires two odd corrections, each
giving a unit projection with an odd integral lift, hence $D_{j+1}$.

When $r>0$ the corrections may be taken to be $\pm1/2$ on $B$
and zero elsewhere, subject to one parity constraint. For
$z^\pm=(a_i\pm a_k)/2$ we may choose signs opposing $z^\pm$
except possibly at a smallest entry in absolute value. Thus
\[
 4\le\frac{\|v_i\|^2+\|v_k\|^2}{2}+\frac r2-D_+-D_-,
 \quad
 D_\pm=\sum_{\ell\in B}|z^\pm_\ell|-2\min_{\ell\in B}|z^\pm_\ell|.
\]
As $|z^+_\ell|+|z^-_\ell|=c_\ell$, the savings $D_++D_-$
are at least $D$, now defined for all $r>0$. For $r\ge2$ this
is at least the sum of any $r-2$ entries $c_\ell$. This excludes
$r=2$ and gives the displayed bounds for $r\ge6$. At distance
one or three put the odd label first. The right side is at most
$2+2R_i$ or $3+R_i$, respectively, both below four.
At distance four two odd labels require
$D\le R_i+R_k-1<\min(R_i,R_k)$, and at distance five an odd
first label requires $D\le R_i$. These bounds give the two
assertions on maximal positions.\qed
\end{proof}

In particular at distance six if three maximal positions of $i$
differ then no maximal position of $k$ can differ. Otherwise the
four largest entries $c_\ell$ would sum to at least $R_k+2R_i$.
Also, for $N$ labels, counting distances one bit at a time gives
$4\binom N2\le jN^2/4$.

\section{Checkerboard sections of ranks seven through nine}
\label{sec:checker11}

Continue to assume that $L$ contains no $E_7$.
We use the notation of Section~\ref{sec:labels}. In each case a
larger checkerboard section has already been treated if it occurs.

\subsection{\texorpdfstring{A copy of $D_9$}{A copy of D9}}
Consider a lift $(x,p)$ and put $U=\sum_i u_i$ as in
\eqref{eq:round11}.
For any extra coset in the section the squared distance to $D_9$ is at
least two, so $U\ge4$. Write $x=s+v$ with $s$ a half-integer tuple
and $\|v\|_1\le1/2$. Since $2s$ is odd-sum integral,
$2x$ reduces modulo $D_9$ to squared norm at most
$1+4\|v\|^2-4\|v\|_\infty\le1$. Thus $2x\in D_9$.
At least eight coordinates of $x$ are half-integral and their number
is even. This yields an $E_8$ on the eight axes, a contradiction.
Hence $D_9$ is primitive. Likewise a nonzero projection with $h_p<1/4$
would give $\sum u_i\ge4-2h_p$ and $\|v\|_1<1$, so $2p$ would
admit a lift of squared norm at most $1+4h_p<2$.

There are at most 18 shortest lifts per nonzero layer by rounding
and the exclusion of six half-integral coordinates. Indeed $r>0$
half-integral coordinates give $2^{r-1}\le16$ nearest choices.
Without half-integral coordinates there are at most nine choices,
except for the odd-sum integral coset with 18 choices at $h_p=1$.
For $h_p>1$ this gives $f_p\le9$, since $r/4\le 2-h_p$.

Take a reduced basis $e,f$ of the planar projection with
$a=\|e\|^2\le b=\|f\|^2$ and $0\le c=2\langle e,f\rangle\le a$.
Then $\|ie+jf\|^2\ge(i^2-|ij|+j^2)/4$.
Up to sign the following table lists all possibilities of squared
norm at most two, and upper bounds on their multiplicities in order.
For $ij>0$ we also use $\|ie+jf\|^2\ge(i^2+j^2)/4$.
\[
\begin{array}{c|l|l}
 j&i& f_{ie+jf}\\ \hline
 0&1,2&18,18\\
 1&0,-1,1,-2,2,-3&18,18,18,18,4,1\\
 2&0,-1,1,-2,2,-3&18,18,4,18,1,1\\
 3&-1,-2&1,1
\end{array}
\]
The entries 4 and 1 follow from $f_p\le1/(h_p-1)$ at
$h_p\ge5/4$ and $h_p\ge7/4$, respectively. The initial bound is
$72+9\cdot18+2\cdot4+5=247$ lines.
If $b\ge1/2$, both $2f$ and $2(f-e)$ have squared norm at least
two, saving $2\cdot17=34$. Assume now $b<1/2$. We have $b>1/4$.
Otherwise both basis vectors have squared norm $1/4$, with horizontal
parts $s+v,s'+v'$ and $\|v\|_1,\|v'\|_1\le1$. For one sign
$s\pm s'$ is an odd-sum integer tuple since there are nine coordinates.
The horizontal part reduces to squared norm at most one since
$\|v\pm v'\|_1\le2$. But $\|e\pm f\|^2\le3/4$, impossible.

Thus $2f,2(f-e)$ have at most nine lifts each, and the same holds
for $2e$. The only exception to check is $a=1/4$ with $2e$ lifting
to an odd-sum integral coset. Then the horizontal part $x$ of a lift
of $e$ has an odd number of half-integral coordinates and all others
integral. There must be at least seven since $\sum u_i\ge7/2$.
Exactly seven would give a shortest lift with seven half-integral
coordinates. With nine, add and subtract a lift of $f$ with horizontal
part $s'+v'$, $\|v'\|_1\le1/2+2b<3/2$. Both horizontal sums reduce
to squared norm at most one for odd integer part, and for even part
to at most $\|v'\|^2\le\|v'\|_1/2<1$. Hence $a+b\ge1$, impossible.
Finally $2e+f,e+2f$ have squared norms strictly above $5/4$,
so at most three lifts each. This gives $247-3\cdot9-2=218$ lines.

\subsection{\texorpdfstring{A copy of $D_8$ without $D_9$}{A copy of D8 without D9}}
By Lemma~\ref{lem:short11} the zero class in $P/2P$ contributes
at most eight lines outside $D_8$. We apply Lemma~\ref{lem:binary11}
to each nonzero class.

Each nonzero class contains at most two projected pairs of squared
norm at most one. For each two, at least one of their half-sum and
half-difference has squared norm at most $1/2$. With three pairs
choose signs so that the second and third vectors differ from the
first by $\pm2p$, for the unique short pair $\pm p$. They must
differ from each other by $\pm4p$, of length greater than two.

We claim that the sum of multiplicities in each nonzero class is
at most 22. The following cases refer to its largest multiplicity.
\begin{enumerate}
\item A label of multiplicity 16 has $R_i=1/2$, $s_i=5$.
Distances four and five are excluded by the five maximal
positions. Distances six, seven and eight would force savings at least
$3/2,2,5/2$ respectively, impossible. Such a label is alone.
\item For multiplicity eight with $R_i=1/2$, we have $s_i=4$. A label at
distance four is unique if present, with differing set the four
nonmaximal positions. Distances five, six and seven require omitting
at least three, two and one maximal positions respectively.
Thus at every distance at least five only maximal positions can be
omitted. These omitted subsets of the four maximal positions have
mutual distance at least four, so there are at most two. If there
is a label at distance four, only distance eight can coexist with
it among these distances. There are at most three labels in total.
A companion of multiplicity at least five must have $R_k=1/2$,
since $R_k<1/2$, $s_k\ge5$ would exclude distance four and force
savings at least one at distance six or two at distance eight.
Hence it too has multiplicity eight and squared height at most
one. There are at most two such layers including the first,
giving at most $8+8+4=20$ lines.
\item For largest multiplicity five through eight with $R_i<1/2$, all
companions are at distance at least six. There are at most four,
since their sets of at most two omitted positions must be at mutual
distance four. If there are at least two companions, all are odd
labels at distance six. For each of them at least three maximal
positions of $i$ differ. Thus no maximal position of the companion
differs and its multiplicity is at most two. This gives at most
$8+4\cdot2=16$ lines. With only one companion the bound is immediate.
\item For largest multiplicity three or four, fix such a label.
It has at least three maximal positions. There is at most one
companion at distance four, since two four-subsets of the at most
five nonmaximal positions differ in at most two positions.
At distance five the omitted triples each contain at least two
maximal positions. If there are three maximal positions, each of
their three pairs occurs at most once in such a triple. If there
are four, the triples must lie inside these four and at most one
is possible. A distance-five companion excludes distance four since
the omitted triple and the four omitted positions would intersect
in at least two places. It allows at most two companions at distance
at least six, since if multiple these omit disjoint pairs, all
disjoint from the triple. This gives at most $3\cdot4+3=15$ lines.
Without a distance-five companion there are at most six labels.
If there are six then four omit disjoint pairs at distance six.
At least one avoids omitting any of the three maximal positions
when $s_i=3$, and when $s_i=4$ some pair omits at most one.
That companion has at most two lifts, so the sum is at most 22.
\item Otherwise, if a label has multiplicity two, fix such a label.
At most three companions are at distance four, since the four-subsets
of the remaining six positions must have disjoint two-element
complements in those six positions. At distance five the omitted
triples must contain at least one of the two fixed maximal positions.
For each fixed position the remaining pairs are disjoint, giving at
most six such companions, all even. There are at most four more at
distance at least six. The total is at most $8\cdot2+6=22$.
If all multiplicities are one, puncture one bit. The radius-one Hamming
balls around the resulting seven-bit labels are disjoint, giving at
most $128/8=16$ lines.
\end{enumerate}
This gives at most $56+7\cdot22+8=218$ lines.

\subsection{\texorpdfstring{A copy of $D_7$ without $D_8$}{A copy of D7 without D8}}
Lemma~\ref{lem:short11} gives at most seven lines in the zero class
outside $D_7$. Call a nonzero class of $P/2P$ high if it contains
a layer of multiplicity 16. A layer of multiplicity eight or sixteen
is alone in its class. Indeed $R_i=1/2$ and $s_i\ge4$, so any other
label must be at distance six or seven. The savings are then at
least $3/2$ or $2$ respectively, both impossible by
Lemma~\ref{lem:binary11}.

\paragraph{Ordinary classes.}
We show that every non-high class contributes at most eight lines.
If $s_i\ge4$ and the largest multiplicity is at most seven, the
only possible companion is at distance six or seven. At distance
six at least three maximal positions of $i$ differ, so no maximal
position of the companion differs, giving multiplicity one.
At distance seven the companion is even and again has multiplicity
one. There cannot be two such companions at distances at least six,
since they would differ in at most two positions.

Suppose an odd label $i$ has $s_i=3$ and all $s_i\le3$. At distance
four at most one companion occurs, since the four differing positions
are forced. Such a companion excludes every other label.
Indeed its three omitted positions include all maximal positions
of both odd labels. A distance-five label measured from $i$ omits
a pair of these positions and is thus too close to the companion.
A distance-six label must omit a position outside the three, making
its distance to the companion four with all the latter's maximal
positions differing, impossible. Distance seven is too close as well.
Without a distance-four companion there is at most one distance-five
label, since its two omitted positions are chosen from three.
No such label can coexist with one at distance six or seven, where
there is room for at most one. This gives at most $2\cdot4=8$.

If the largest multiplicity is two, fix such a label. At distance
four the differing positions avoid its two maximal positions, giving
at most one companion since two four-subsets of five differ in at
most two positions. At distance five the omitted pairs are disjoint
and each contains at least one maximal position, giving at most two
companions. They cannot coexist with distance six or seven, where
at most one label is possible. Thus at most four labels occur.
If all multiplicities are one, the inequality $4\binom N2\le7N^2/4$ gives at most eight.

\paragraph{Sums of two high classes.}
Each high layer has five half-integral positions. Call the remaining
two its marked pair. Distinct high classes have distinct marked pairs.
Otherwise orient the two lifts with the same five half-integral
positions so their entries there agree modulo $D_5$, possible since
negation interchanges the two spinor cosets in odd rank. Their
remaining components $u,v$ have squared norm $3/4$. The difference
lifts with zero horizontal part on those five positions, and the sum
with an odd integer part, so $\|u-v\|^2\ge2$ and $\|u+v\|^2\ge1$.
Both are equalities. The unit direction $u+v$ extends $D_5$ to
$D_6$ using the odd lift. The first lift has component $1/2$ on
this direction and forms $E_7$ with that $D_6$, a contradiction.

Take shortest lifts $(x,p),(y,q)$ in distinct high classes.
For any $r\in P$ in the sum class we claim
\[
                  h_r<3/2\quad\Longrightarrow\quad r=\pm p\pm q .
\]
Suppose otherwise. Fix a lift of $r$ and take the four half-sums
of this lift with independent signs on the other two lifts. All
their projections are nonzero and belong to $P$. The horizontal
parts can be corrected by the same element of $\tfrac12D_7$ to give
lattice vectors, since changing a sign subtracts a lattice vector.

For each choice let $u_i$ be the corrected distances to the integers
and $M=\max_i u_i$. Let $C$ be the set of positions half-integral in
both $x,y$, of size three or four. Write $U=\sum_{i\in C}u_i$ and
$V=\sum_{i\notin C}u_i^2$. The squared distance to $D_7$ is bounded by
\[
  1+M(U-2)+V\le 1+UV/2,
\]
since $U\le2$ and $V\le2M$. For sign choices $(+,+),(-,-)$ the
values of $U$ agree, as they do for $(+,-),(-,+)$. These two
values sum to $|C|/2$, since changing one sign complements each
common error $u_i$ to $1/2-u_i$.

On either pair of sign choices the sum of the two values of $V$
is at most $1+(3/4-h_p)+(3/4-h_q)$. To see this, at a position
half-integral in just one horizontal part let $t$ be the absolute
entry of the other there. The two corrected coordinates differ by
a half-integer plus or minus $t$, so the errors sum to at most
$1/2+t$. As each is at most $1/2$, the squares sum to at most
$1/4+t^2$. A position half-integral in neither contributes at most
$1/2$. There are four positions of the first kind or two of the
first and one of the second, and the squared non-half-integral
entries in $x,y$ sum to $(3/4-h_p)+(3/4-h_q)$.
Consequently averaging over the four sign choices yields
\[
  2\le 1+\frac{5/2-h_p-h_q}{4}
        +\frac{h_p+h_q+h_r}{4},
\]
contradicting $h_r<3/2$. This proves the claim.

The high classes form a sum-free set $S$. In fact if their sum class
were high, the claim would force its horizontal part to be congruent
to $\pm x\pm y$ modulo $D_7$. This is integral in at least three
positions, whereas a high layer has five half-integral positions.
Suppose there are at least seven high classes. Restrict $S$ to
any seven of them. Fix two members with sum $g$. Among the eight cosets of
$\{0,g\}$ in $P/2P$, at most four meet $S$. Indeed translation
by the first high class sends each occupied coset to an empty one,
since both summands of $g$ belong to $S$ and $S$ is sum-free.
Thus every sum of two distinct members has
at least three disjoint representations by such pairs.

View the corresponding distinct marked pairs as edges of a
graph on seven vertices. If some high projection $p$ has $h_p<3/4$,
then for each other high projection $q$ at least one choice of
$r=p\pm q$ has $h_r<3/2$. Every vertex in the symmetric difference
of their two marked pairs is a nonintegral position in the horizontal
part of a lift of $r$. By the claim, $r$ must be a signed sum for
every other representation of its class. Thus every such vertex
belongs to the union of the two marked pairs in each representation,
and has degree at least three. Since no vertex lies on seven edges,
each nonisolated vertex occurs in such a symmetric difference with
the fixed edge of $p$. Thus at most four vertices have positive degree,
contradicting the existence of seven distinct edges.

Consequently $h_p=3/4$ for every high projection. All marked
positions then have zero entries. For distinct high classes the
horizontal part of each sum or difference has two or four
half-integral positions and is otherwise integral. It reduces
to squared norm at most one, so $\|p\pm q\|^2\ge1$ and
$|\langle p,q\rangle|\le1/4$. The normalized projections in
dimension four have absolute inner products at most $1/3$. Applying
the trace and rank inequality to their Gram matrix yields
$|S|^2/4\le |S|+|S|(|S|-1)/9$, contradicting $|S|\ge7$.
This gives at most $42+6\cdot16+9\cdot8+7=217$ lines.

\section{\texorpdfstring{A $D_6$ section without $D_7$ or $E_7$}{A D6 section without D7 or E7}}\label{sec:d6layers}
We show that $L$ has at most 218 shortest lines in this case.
The difficulty here is that many projected classes can have eight
lifts, and a few can even have sixteen. We first treat the case
where no layer has sixteen lifts. When such layers do occur, their
projections are orthogonal, and we count the other classes in cosets
of the subspace generated by these projections modulo two.

The projection $P$ has rank five, so $G=P/2P$ has order 32.
The zero class gives just 30 lines in $D_6$ since every nonzero
projection has squared length above $1/2$. We call the total
multiplicity of a nonzero class its \emph{weight}.

\begin{lemma}\label{lem:sixlabels}
A layer of multiplicity at least three is alone in its class.
A nonzero class containing only layers of multiplicity at most
two has weight at most four.
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:binary11} with $j=6$. For a label of
multiplicity at least three we have $s_i\ge3$. A companion would
have to be at distance six, where all its maximal positions
would differ, contradicting the observation after the lemma.

There are at most four labels by $4\binom N2\le6N^2/4$.
If a layer has multiplicity two, fix its odd label. Distance
four forces all four differing positions and distance six
precludes a third label. There is at most one label at distance
five, since two such labels would differ in at most two positions.
Nor can distances four and five occur together, since the even
label would have to be at distance five from both odd labels.
Thus there are at most two labels when a multiplicity is two,
which proves the bound.\qed
\end{proof}

\paragraph{Three classes containing one large layer.}
Let $A$ denote the set of nonzero classes of $P/2P$ with a layer of multiplicity
eight or sixteen. Such a layer has at least four half-integral positions
and squared projected height at most one. Let $B$ denote the set of classes with a
layer of multiplicity five or six. For these the horizontal parts are
odd integer tuples plus residuals of absolute value $R$ on at least
five positions, with $0<R<1/2$. The squared projected height is at most
$1+2R-5R^2$.

For any three classes from $A\cup B$ summing to zero, at least one of
which lies in $A$, the three corresponding projections admit signs
with sum zero. To prove this, choose shortest lifts $(x_i,p_i)$ for
the three classes, with the first in $A$. Take all eight signed
half-sums of the lifts with the same horizontal correction from
$\tfrac12D_6$, chosen to put the first in the lattice. Changing a
sign subtracts a lattice vector, so all eight are in the lattice.
Suppose none of their projections vanishes. For any one of these
eight choices, let $u_j$ be the horizontal distances to the integers
and $M=\max_j u_j$. On four half-integral positions $I$ of $x_1$,
flipping its sign exchanges $u_j$ and $1/2-u_j$. In particular
$\mathbb E u_j=1/4$ and $\mathbb E u_j^2\le1/8$ on $I$.

Choose $k\in I$ where every lift from $B$ attains its maximum residual.
The squared horizontal distance to $D_6$ satisfies
\[
 D\le1+\sum_{j\in I}u_j^2+2M^2-2M
   \le1+\sum_{j\in I}u_j^2+2u_k^2-2u_k.
\]
Consequently $\mathbb E D\le5/4$ minus the sum of the four deficits
$1/8-\mathbb E u_j^2$, counting the deficit at $k$ two extra times.
For a layer from $B$ with parameter $R$, on each of its maximal
positions in $I$ the deficit satisfies
\[
 1/8-\mathbb E u_j^2=\mathbb E u_j(1/2-u_j)\ge R(1/2-R)/2 .
\]
Indeed $u(1/2-u)$ for the distance $u$ to the integers equals the
periodic extension of $t(1/2-t)$ from $[0,1/2]$. Flipping the sign
of the given lift shifts its argument by $R$ up to sign and period.
The sum of two such translates is concave between consecutive
breakpoints, and equals $R(1/2-R)$ at each breakpoint.

Use half this estimate for each of the at most two layers from $B$,
counting at least five positions with repetition for each. The loss
per such layer is at least $5R(1/2-R)/4$, strictly more than its
excess $(2R-5R^2)/4$ in the average squared projected norm
$\sum_i\|p_i\|^2/4$ above the baseline $3/4$. Thus the average
squared norm after horizontal reduction is less than two if a layer
from $B$ occurs, a contradiction.

For three layers from $A$ we require equality throughout. Each has
exactly four half-integral positions and its other coordinates are
integral, since each squared projected norm is one. Equality for every
$k\in I$ forces all six rounding errors to be equal for each sign
choice, and each to equal zero or $1/2$. Flipping the first sign
exchanges these values on precisely four positions, impossible.

This proves the signed relation. Three layers from $A$ must then each
have exactly four half-integral positions, with disjoint complementary
pairs, since no position is half-integral in all three. Two layers
from $A$ and one from $B$ are impossible, since at a common
half-integral position meeting a maximal residual of $B$ the signed
horizontal sum cannot be integral. For one layer from $A$ and two
from $B$ the same comparison at $k$ forces $R+S=1/2$ for the two
parameters.

\paragraph{Layers of multiplicity six.}
Their classes form a sum-free set. Indeed write the three horizontal
parts as odd integral tuples plus $R_i\sigma_i$ for sign strings
$\sigma_i$. A signed relation of projections requires the signed
residual sum to be integral of odd coordinate sum. To reach one in
absolute value in any position all signs there must agree and
$\sum R_i=1$. Then no coordinate can sum to zero since $R_i<1/2$,
contradicting odd parity in six coordinates.

Otherwise all signed half-sums have nonzero projection. Subtract
the odd integral tuples first, giving vectors of squared norm
$1+2R_i$. Before subtracting these tuples the same horizontal
correction in $\tfrac12D_6$ works for all signs. Afterwards twice
the correction is an odd integral tuple with fixed coordinate
parities, whose sum changes by two modulo four on flipping any
one summand. Thus we can correct by $\pm1/2$ on a fixed set of
$r=1,3,5$ positions, with one sign parity constraint that toggles
on each flip. Let $R=\max R_i$. Choose the
first $r-1$ correction signs to oppose the largest-parameter summand.
The final correction sign is a fixed sign times the product of all
three summand signs, since $r-1$ is even. The average squared norm
is therefore
\[
 (3+2\textstyle\sum R_i+r)/4-(r-1)R/2<2,
\]
a contradiction.

\subsection{No layer of multiplicity sixteen}
\paragraph{At most sixteen classes of multiplicity eight.}
Suppose there are no layers of multiplicity sixteen, and write
$a=|A|$, $b=|B|$. If $a\ge17$, then $A+A=G=P/2P$, so every class
in $A$ occurs in a triple from $A$. All chosen projections therefore
have length one and their horizontal parts have four half-integral
and two integral positions. Let $W\subseteq P$ be the lattice they
generate. It has rank five and odd index, since their parities span
$G$. The horizontal coordinates of lifts, reduced modulo $\Z^6$,
give a linear map from $W/2W\simeq G$ into $\mathbb F_2^6$, recording
the half-integral positions. Every image has weight zero, two or four,
being the sum of two masks of weight four. Hence any horizontal part
reduces modulo $D_6$ to squared norm at most one. Thus $W$ has minimum
one, and every unit vector has mask of weight four, since the only
alternative is an odd integral lift generating $D_7$.

A rank-five lattice with at least 17 shortest lines is similar to $D_5$.
For clarity we derive this from the classical classification of perfect
forms in rank five~\cite{CSper}.
One can complete the shortest vectors to those of a perfect form
on the same abstract lattice. Indeed, while the form is not determined
by the equalities, vary it linearly while preserving these equalities,
in a direction decreasing some squared length. Stop at the first new
equality, which increases the rank of the constraints. Such a first
equality occurs before singularity by the determinant lower bound at
fixed minimum and local finiteness of the inequalities on the positive
definite cone. The three perfect forms $D_5,A_5,A_5^{+3}$ have
20, 15 and 15 shortest lines respectively. In $D_5$ coordinates for
the resulting completion, at least seven coordinate pairs retain both
$e_i+e_j$ and $e_i-e_j$ as unit vectors of the original form.
These pairs form a connected nonbipartite graph on five vertices.
The diagonal entries of the original form sum to one on its edges,
so all are $1/2$. For every coordinate pair the two squared lengths
then sum to two and are at least one, proving the claim.
But $0,e_1-e_5,\ldots,e_4-e_5$ would now have masks of mutual
distance four. This is impossible since $4\binom52>6\lfloor25/4\rfloor$.
Thus $a\le16$.

\paragraph{Counting classes.}
We prove $2a+b\le32$. We call the three nonzero elements of a
two-dimensional binary subspace a triangle, and the seven nonzero
elements of a three-dimensional binary subspace a Fano plane.
A Fano plane cannot have all seven of its triangles represented by
signed relations between the corresponding projections. Indeed, take
independent classes with projections $x,y,z$, also independent over
the reals by reduction modulo two. Change signs so the first two
pair sums are represented by $x+y,y+z$. The relation between the
three pair sums forces the third to be represented by $x-z$.
The seventh projection would lie in each of
$\langle x+y,z\rangle,\langle y+z,x\rangle,\langle x-z,y\rangle$,
whose intersection is zero. In particular $A$ contains no Fano
plane. For a triangle in $A$, each other coset of its binary subspace
can contain at most three elements of $A\cup B$, since the other six
triangles of the resulting Fano plane would each meet $A$.

Set $X=A\cup\{0\}$ and let $K$ be the stabilizer of $X+X$ in $G$,
of order $k$. By the exclusion of triples with two members of $A$
and one of $B$, we have $B\cap(X+X)=\varnothing$. Kneser's addition theorem~\cite{Devos} gives $|X+X|\ge 2|X+K|-k$. This suffices if $k\le2$ or
$k=32$, using $a\le16$. For $k=4$, the image of $X$ in $G/K$
either is a singleton or spans the entire quotient. Indeed, a
nonsingleton subset containing zero in a space of dimension at most two has a
sumset with a nontrivial period. In the spanning case $|X+X|\ge28$,
so only $a\ge15$ needs attention. There must then be exactly four
cosets and $X$ fills them all, giving a forbidden Fano plane.
For $k=8$ or $16$ the image must likewise be a singleton.
It remains to consider $X\subseteq K$ and $a>k/2$.
There is then a triangle in $A$, so the coset bound gives
$a+b\le24$, sufficient for $a\le8$.

We now have $k=16$, $a\ge9$ and $B\subseteq G\setminus K$.
The triangle bound gives $a,b\le12$ separately by counting four
cosets on each side. Thus only $a=11,12$ need consideration.
Every element of $A$ occurs in a triangle in $A$, so all these
projections have length one and masks of weight four.
The at most four missing nonzero elements of $K$ contain a triangle.
Otherwise there is a linear functional taking value one on all of
them, since no odd subset sums to zero, giving a forbidden Fano
plane in its kernel. Thus $A$ consists of the three nonzero cosets
of some two-dimensional subspace $U$ in $K$, with at most one
deletion. Index the three cosets by $i=1,2,3$ and their members by
$u\in U$, taking representatives summing to zero. Arrange any
deletion in the third coset away from index zero.

The masks $m_i(u)$ are constant on each of these cosets. Indeed
$m_1(u)+m_2(v)=m_3(u+v)$ whenever defined, by the signed relations.
Comparing two defined values of $m_3$ shows that shifting the index
by any $h\in U$ changes all masks by a common vector $d_h$. To see this,
write $h=w+w'$ with both third indices present, and subtract the
relations for $w,w'$ holding either of the first two indices fixed.
The three masks at zero sum to zero and have disjoint complementary
pairs. For each of them choose an index and its translate by $h$
where both are defined. More explicitly, choose $u,v$ with $u+v$
and $u+v+h$ both present in the third coset. Each of the masks
$m_1(u),m_2(v),m_3(u+v)$ retains weight four upon adding $d_h$.
Their supports therefore each meet $\operatorname{supp}(d_h)$
in half its size, whereas each position occurs twice among the
three supports. Hence $d_h=0$.

The corresponding projections span a real four-space $V$.
Indeed all lie in the span of the four first-coset projections
and the second projection at index zero, using triangles through
the third and second indices zero, respectively. To obtain a
nontrivial relation between these five generators, use the
triangle on indices $u,v,u+v$, where $u,v$ are distinct nonzero
elements of $U$ and $u+v$ is present. Substituting for the second
and third projections by the indicated triangles gives coefficients
$\pm1$ on the first projections at $u,v,u+v$. The lower bound on
dimension follows from binary independence.

Orient the projections of $B$ to have positive coordinate perpendicular
to $V$, possible by independence modulo two. If $b_1+b_2\in A$
for two classes in $B$, their projections must then differ by the
corresponding unit projection, up to sign. Suppose that three
classes in one coset of $U$ outside $K$ and two in another belong
to $B$ and all six cross sums belong to $A$. The six differences
have the same mask $I$. Relative to a fixed opposite vertex, the
horizontal residuals on $I$ must have opposite signs at every
position, because the two parameters sum to $1/2$ and the
differences are half-integral on $I$. On the remaining positions
the residuals agree, since their differences are integral.
The horizontal parts at vertices on the same side therefore agree
modulo $D_6$ because their odd integer parts agree modulo $D_6$, and the
common opposite parameter determines their own parameter.
Thus within each side the squared projected distances are at least
two, while all cross distances are one. This contradicts the variance
identity, since the mean squared cross distance is at least the sum
of the within-side variances $2/3+1/2>1$.

If $a=12$ and $b\ge9$, the four cosets outside $K$ include one
with at least three members of $B$ and another with at least two,
a contradiction. If $a=11$ and $b\ge11$, take a coset with at least
three members. Of the three other cosets, only one can give cross
sums meeting the deleted class. One of the two remaining cosets
must have at least two members, since $4+4+1+1<11$. This finishes
the proof that $2a+b\le32$.
In particular the total number of shortest lines is at most
$30+31\cdot4+4a+2b\le218$.

\subsection{Exceptional projections and signed half-sums}
A layer of multiplicity sixteen has five half-integral entries.
Call the remaining coordinate exceptional. If its absolute value
is $a\in[0,1/2)$ then the squared projected length is
$3/4-a^2=1/2+d-d^2$ for $d=1/2-a$.

\begin{lemma}\label{lem:sixlarge}
Distinct layers of multiplicity sixteen have orthogonal projections,
distinct exceptional coordinates and the same value of $a$. If
three or more occur then $a=0$. The sum of any two of their
classes has weight four.
\end{lemma}
\begin{proof}
Take projections $p,q$ of two such layers with parameters $d,e$.
Write their horizontal parts as $s+v,t+w$ where $s,t$ are nearest
half-integer tuples. The residuals have just one nonzero entry
each, of absolute value $d,e$, respectively. The half-integer tuples
give two classes modulo $D_6$, each equal to its negative.
If $s,t$ have the same class, lift $p\pm q$ using $v\pm w$.
Averaging squared norms gives $2\le h_p+h_q+d^2+e^2=1+d+e$,
so $d=e=1/2$. At an integral exceptional coordinate either nearest
half-integer is possible, and changing the choice switches the
class. We can therefore assume that $s,t$ have opposite classes.

For either sign lift $p\pm q$ using $v\pm w$ plus a signed
coordinate vector chosen to minimize the norm. Averaging gives
\[
 2\le h_p+h_q+1+d^2+e^2-\|v+w\|_\infty-\|v-w\|_\infty
 =2+d+e-2\max(d,e).
\]
Thus $d=e$ and both lifts have squared length two. Equal exceptional
coordinates would yield $v\pm w=0$ for one sign, giving the excluded
odd integral coset at squared height one. With distinct coordinates
the horizontal norms agree, forcing $p\perp q$. Each of $p\pm q$
gives two shortest lifts by the tie at the two exceptional positions.
These projections are in the same class, of weight four by
Lemma~\ref{lem:sixlabels}, since any larger layer would be alone.
If $d<1/2$ the half-integer classes of distinct layers must be
pairwise different, so there are at most two.\qed
\end{proof}

Write $n_1,\ldots,n_N$ for the projections of multiplicity sixteen,
one per pair, with $N\ge1$. By Lemma~\ref{lem:sixlarge} we can
number the coordinates so that $n_i$ has exceptional coordinate $i$.
As the projections are mutually orthogonal, $N\le5$.
These projections have
independent parities. Indeed a nonempty half-sum of $k$ of them has
squared norm at most $3k/16$, excluding $k\le2$. For $k\ge3$ any
lift would have horizontal distances $1/4$ at the positions outside
the chosen $k$ when $k$ is odd, or inside them when $k$ is even.
For $k=3,4$ the rounding bound $1+\sum u_i^2-2\max u_i$ gives at
most one, since at least three coordinates have distance $1/4$ and
$3/16+3M^2-2M\le0$ on $[1/4,1/2]$. For $k=5$ average over the signs.
One distance is $1/4$ and the other five are zero or $1/2$ with
equal probabilities. The correction cost is at most $1/2$, and
vanishes unless all five are zero, so the mean squared horizontal
distance is at most $1/16+5/8+1/4$. In each case the combined norm
bound contradicts the minimum. We also use $n_i$ for its parity.

We next give restrictions on other sums. The
symbols $p,w$ denote projections admitting shortest lifts, where $p$
has multiplicity eight and $w$ is arbitrary. Let $X$ be the two
positions of $p$ outside its four half-integral positions. In each
row the indicated list has sum zero modulo $2P$. The conclusion
applies if no choice of signs gives actual sum zero. Write $x_w$ for
the horizontal part of the chosen shortest lift.
\[
\begin{array}{c|l|l|l}
 &\text{list}& X & \text{conclusion}\\ \hline
1& n_1,p,w &12&\text{impossible}\\
2& n_1,p,w &23&\text{impossible}\\
3& n_1,n_2,p,w &12& x_w=0,\ a=0,\ (x_p)_X=0\\
4& n_1,n_2,p,w &23&\text{impossible}\\
5& n_1,n_2,p,w &34&\text{impossible}\\
6& n_1,n_2,n_3,w &&\text{impossible}\\
7& n_1,n_2,n_3,n_4,w && (x_w)_{1,2,3,4}=0
\end{array}
\]
Here $12$ abbreviates $\{1,2\}$ and similarly elsewhere. Relabelling
is understood.

\paragraph{Verification by averaging.}
Write the prescribed horizontal parts before $w$ as $b_i+r_i$,
where $b_i$ has entries $\pm1/2$ on the half-integral positions
and zero otherwise, and $r_i$ is supported on the remaining
positions with entries of absolute value strictly below $1/2$.
Let $z$ be the horizontal part of the last lift and $p_i$ the
prescribed projections. For independent uniform signs $s_i$ the
signed half-sums can be corrected horizontally to belong to the
lattice. With $d\in D_6$ fixed, they have the form
\[
 \tfrac12\left(D+z+\sum s_i r_i,\ w+\sum s_i p_i\right),
 \qquad D\in d+\sum s_i b_i+2D_6 .
\]
Here we choose one sign of the final vector and use the same
correction $d/2$ for all signs of the others. All projections
are nonzero by hypothesis. Choose $D$ symmetrically under simultaneous
reversal of the $s_i$, possible since $-d\equiv d\pmod{2D_6}$.
Then $\mathbb E D=0$ and averaging four times the squared norms
gives
\[
 T:=\mathbb E\left(\|D\|^2+
             2\left\langle D,\sum s_i r_i\right\rangle\right)
 \ge 6-\sum_i(2-\|b_i\|^2).
\]
The right sides in rows 1--2, 3--5, 6 and 7 are respectively
$17/4,7/2,15/4$ and $3$.

Reduce the entries of $D$ modulo two to $0$, $\pm1/2$ or $\pm1$,
calling the last positions active. The only remaining condition is
the coordinate sum modulo four. With two or more active positions
the active signs can be chosen uniformly subject to this condition,
so each is unbiased. A single active position has a forced sign.
With none, one half entry may have to be changed to the opposite
sign and magnitude $3/2$, increasing the squared norm by two.
Before this change the half entries have zero expected cross term,
as their values depend only on signs indexed by nonzero $b_i$ entries
at that position. At a singleton active position, or when changing
one half entry, the absolute contribution or extra contribution
from each residual there is strictly less than one or two,
respectively. All choices of positions to change below may be
made invariant under simultaneous reversal.

In row 1, position one has fixed activity, position two is half
and the four remaining activity bits are simultaneously complemented
by changing one sign. Thus the initial expected squared norm is
$9/4$ plus the activity of position one. If it is active, it is
alone with probability at most $1/2$, and the two residuals there
add less than one in expectation. If inactive, changing the half
entry costs strictly less than four including its one residual,
with probability at most $1/2$. This gives $T<17/4$.
In row 2 three positions are half and three have complementary
activity patterns, so the initial mean is $9/4$. Only a change
at a half entry can cost extra, again with probability at most $1/2$
and at cost strictly below four.

In row 3 all six positions are half. Change one of the last four
if necessary. The mean is at most $3/2+2=7/2$. Equality requires
a change for every sign choice, and every resulting lift must
be shortest. For a fixed sign choice let $D_j$ denote the initial
half entries. Changing the entry at any position $j$ has the same
base cost, so
\[
 D_j\left(z+\sum s_i r_i\right)_j
 \le D_l z_l\qquad(l=3,4,5,6)
\]
since a larger product would yield a shorter lift. The two sides
have mean zero, hence equality holds at every sign choice.
For $l\ge3$ the sign of $D_l$ is a fixed sign times $s_1s_2s_3$,
whereas $D_1$ depends only on $s_2$, and its multiplier is a
linear combination of $1,s_1,s_3$. Orthogonality of sign monomials
forces every product to vanish. Thus $z$ and all $r_i$ vanish.

In row 4, positions one and three have independent fair activity
bits, the others are half. The initial mean is two. A change at
a half entry, chosen outside the residuals, costs two with probability
at most $1/4$. A singleton active position occurs with probability
$1/2$ and has one residual. Hence $T<7/2$.
In row 5 the first four positions have activity bits given, up to
fixed offsets, by the pairwise products of the three signs,
the last of these products repeated. The last two coordinates are
half. The initial mean is $5/2$. If the repeated bits are opposite,
there is always an active position and a singleton occurs with
probability at most $1/4$. If equal, either no activity occurs
with probability $1/4$ and no singleton is possible, or singletons
occur with probability $1/2$ and no change is needed at a half entry.
A singleton has only one residual and changes at a half entry do
not affect residuals. Again $T<7/2$.

In rows 6 and 7 all prescribed residuals vanish. In row 6 the first
three activity bits are the three pairwise sign products up to fixed
offsets. The other positions are half, so $T\le9/4+2/4<15/4$.
In row 7 the first four positions are half and the last two have
fair activity bits. Thus $T\le2+2/2=3$. Equality requires that
both activity bits vanish simultaneously with probability $1/2$
and that a half entry must then be changed. As in row 3, the four
initial products $D_jz_j$ must be equal, since changing any one
of the first four entries gives the same mean. Conditional on the
two bits vanishing, the product of the four signs is fixed and
each $D_j$ is a fixed sign times $s_j/2$. Any two of these signs
are independent, forcing all four $z_j$ to vanish.

\paragraph{A neighbor of a layer of multiplicity eight.}
By rows 1 and 2, the only possible layers in the class of $p+n_i$
are over $p\pm n_i$. Its weight is at most four. We record when it
can equal four. We can make the half-integral entries of both lifts positive.
First change coordinate signs at the four half entries of $p$.
Change the signs of the common half entries of the other lift modulo
$D_6$, correcting parity at an additional half entry outside that
common set. Change coordinate signs there if needed.

If $i\in X$, take $i=1$, $X=\{1,2\}$. Write the three remaining
entries as $\alpha$ for $n_i$ and $b,c$ for $p$. After deleting
the common integral parts the two sums have first coordinates
$(\alpha\pm b,1/2\pm c)$ and four zeros, since the four common
positions contribute an even integer sum. Each has multiplicity
at most two. Multiplicity two requires
$|\alpha\pm b|+1/2\pm c=1$ by the two possible parity roundings.
Both equalities would give $2\max(|\alpha|,|b|)=1$, impossible.

If $i\notin X$, let $x,y,z$ denote the absolute values of the
three non-half entries of $n_i,p$ combined. The two sums have
horizontal rounding errors $1/2-x,1/2-y,1/2-z$ and three zeros.
With any zero among $x,y,z$, the multiplicity per layer is one,
two or four. If exactly two vanish, the two layers cannot both
contribute since the average of their reduced squared norms is
$5/2-x-y-z>2$. If none vanishes, parity correction, when required,
adds $2\min(x,y,z)$ and gives one choice per minimum.
The parity requirement is the same for both sums because the three
common half positions change integer parity, as do the other three
rounded positions together. If both layers contribute with a tie
for the smallest value, their average squared norm would be
$5/2-x-y-z+2\min(x,y,z)>2$. Thus weight four requires
$x=y=z=0$, so $a=0$, $h_p=1$ and $|\langle p,n_i\rangle|=1/4$.
Its four lifts come from one layer of squared height $5/4$ with
three half positions including $i$.

\paragraph{Opposite corners.}
For $N\ge2$, a class $p+n_i+n_j$ has weight at most four. For any actual shortest lift there, rows 3--5 either force
$x_w=0$ or give $w=\pm p\pm n_i\pm n_j$.
For $\ell\in\{i,j\}$ we have
$|\langle p,n_\ell\rangle|\le 1/4$.
To see this, if $\ell\notin X$ both reduced sums have squared
norms at most $5/2\pm2\langle p,n_\ell\rangle$ by the preceding
formula. If $\ell\in X$ the horizontal parts after subtracting the
common integer entries are $(\alpha\pm b,1/2\pm c)$. The two
unreduced squared norms are
$2\pm(2\langle p,n_\ell\rangle+2\alpha b+c)$,
so $|\langle p,n_\ell\rangle|\le |\alpha b|+|c|/2$.
More precisely, both are shortest and
$|\alpha\pm b|+1/2\pm c\le1$ by comparison with the roots.
Consequently $2\alpha b+c\le1/2-|\alpha+b|+2\alpha b\le1/2$
and $2\alpha b+c\ge-1/2+|\alpha-b|+2\alpha b\ge-1/2$.
This proves the claimed bound. A signed sum $w$ has at least
two half-integral positions, common to all three masks. Thus
multiplicity five or six is impossible. Multiplicity eight or
sixteen is impossible too, since the same inner product bound,
or orthogonality for multiplicity sixteen, gives
$h_{n_i}\le |\langle w,n_i\rangle|+|\langle p,n_i\rangle|
\le1/2$. This proves the weight bound.

\subsection{Pairs modulo one exceptional projection}
Let $n=n_i$ be fixed. For two neighboring classes in $B$ joined
by $n$, the signed relation proved above allows us to choose their
projections as $q,q-n$. Their parameters $R,S$ sum to $1/2$.
Both have maximal residual at all positions except possibly $i$,
since the difference must be half-integral there. In particular
a layer of multiplicity five can have such a neighbor only in
one direction. If both have multiplicity six, their residual
signs are opposite off $i$, and equal at $i$ since the difference
there cannot be half-integral. Thus $a=|R-S|$. If $a=0$ and one
multiplicity is six and the other five, then the parameter of
the former is strictly smaller than $1/4$ since the residuals
agree at $i$.

Suppose $N=1$. The 15 pairs of classes other than $\{0,n\}$
have weight at most twelve each. Equality takes one of two forms.
Type $F$ has weights eight and four, with the conditions proved
above, and type $G'$ has weights six and six. We claim the full
pairs form a sum-free set in the quotient of order 16.

Three pairs of type $G'$ would contradict the sum-free property
for multiplicity six. Two of type $F$ with one of type $G'$ violate
the exclusion of triples with two layers from $A$ and one from $B$.
For one of type $F$ and two of type $G'$, we have $a=0$, so both
members of each $G'$ have parameter $1/4$. The scalar products of
their projections with $n$ are $\pm3/8$ by the signed relation
within each pair. The scalar product for the multiplicity-eight
projection is $\pm1/4$, incompatible with a signed relation between
the three layers.

Finally three type $F$ pairs would give either three layers of
multiplicity eight summing to zero in $G$, impossible by the common
half position $i$, or two such layers together with the layer of
multiplicity four in the third pair. The latter three projections
cannot admit a signed relation either, by their common half
position $i$. Use the signed half-sum estimate above with $k=i$.
The error at $i$ is always $1/4$, giving deficit $1/16$ counted
three times, whereas the projected excess is only $1/16$.
This proves the claim. At most eight pairs are full by translating
by any member of a sum-free set, so we obtain at most
$30+16+8\cdot12+7\cdot11=219$ lines.

\paragraph{Excluding equality in the pair count.}
Suppose eight pairs are full, and the other seven have weight eleven.
The sum of any two distinct full pairs is then a pair of weight
eleven. That pair must consist of weights eight and three whenever
the two full pairs are both $F$ or both $G'$, since a pair of
weights six and five would violate respectively the two-$A$
exclusion or the sum-free property for multiplicity six.

There cannot be two type $F$ pairs. Indeed the two layers of
multiplicity eight in them have common half position $i$, so the sum
of their classes is the class of weight three in the resulting pair.
Write $p$ for the projection of multiplicity eight in this last pair.
Since $a=0$, we must have $i\in X$. Otherwise the reductions of
$p\pm n$ have a half-integral position and hence multiplicities
one, two or four when positive, with two excluding any second
contribution as proved above. In the case $i\in X$ both layers
$p\pm n$ contribute, one with multiplicity two, say projection $w$.
In the notation above $t=|b|\in(0,1/2)$ and
$h_w=1+2t-2t^2$ by the tie. A signed relation of $w$ with the
original two multiplicity-eight projections is impossible since
the entry at $i$ has absolute value $t$. At $k=i$ the signed
half-sum rounding errors are $t/2$ and $1/2-t/2$, giving deficit
$t(1-t)/4$ counted three times, more than the projected excess
$t(1-t)/2$. This is a contradiction.

Nor can there be two type $G'$ pairs. If $a=0$, write $p$ for
the resulting projection of multiplicity eight. The signed relation
with two multiplicity-six layers gives $\langle p,n\rangle=0$,
since $|\langle p,n\rangle|\le1/4$ and the other scalar products
are $\pm3/8$. The horizontal cosets for $p\pm n$ then differ by
an odd integral tuple and the projections have equal length.
If there is a half-integral position their multiplicities are
equal. Otherwise $i\in X$, and each contributes at most two.
When both contribute with no half-integral position the two
roundings have different costs by the odd parity difference, a
contradiction. Thus their combined weight cannot be three.

If $a>0$, choose in each of two type $G'$ pairs the projection
$q$ of smaller parameter $R<1/4$, oriented so the other projection
is $q-n$ with parameter $S=1/2-R$. Then
$\langle q,n\rangle=(h_n+a)/2$ since $h_q-h_{q-n}=a$.
The signed relation for the resulting projection of multiplicity
eight must use one of each parameter. If $q,q'$ are the chosen
projections, it therefore gives $p=\pm(q+q'-n)$, since the
alternative difference has scalar product of absolute value $h_n$
with $n$. Write the residuals of the chosen lifts as $R\sigma$
and $R\sigma'$. Comparing each with its partner shows that a lift
of $n$ has horizontal part modulo $D_6$ equal to $\sigma/2$
off $i$ and $(R-S)\sigma_i$ at $i$, and similarly for $\sigma'$.
The signs thus agree at $i$ and differ at an even number of the
other five positions. In $q+q'-n$ the position $i$ is half-integral,
and the other half-integral positions are precisely those where
the signs differ. This odd total is impossible. We conclude that
the bound for $N=1$ is at most 218 lines.

\subsection{Squares modulo two exceptional projections}
Consider a coset of $\langle n_1,n_2\rangle$ outside this subspace.
If a class has multiplicity eight, its neighbors and opposite
corner each have weight at most four, giving at most 20 lines.
The same bound holds if there are at most two members of $B$.
With three or four members, choose one of them adjacent to two
others in $B$. The central multiplicity must be six, since a
multiplicity-five layer has at most one neighbor in $B$.
If both neighbors have multiplicity five, the opposite corner
cannot be in $B$, giving at most 20 lines. It remains to consider
a central projection $q$ of multiplicity six with at least one
neighbor of multiplicity six.

Choose the signs of $n_i$ so the neighbors are over $q-n_i$.
Write the central residual as $R\mathbf{1}$ by coordinate sign
changes. Both neighbors have parameter $S=1/2-R$ and residual
$-S$ off their exceptional position, and for a neighbor of
multiplicity six the remaining entry is $S$. Thus $a=|R-S|$.
A multiplicity-five neighbor would have remaining entry $2R-S$
since its difference from $R$ has absolute value $a$ and it is
strictly smaller than $S$ in absolute value. This requires $R<S$.
Take that neighbor second and put $a=S-R$.
Then $h_{q-n_1}=h_q-a$ and $h_{q-n_2}=h_q-a+4Ra$.
By orthogonality, $q-n_1-n_2$ has squared norm $h_q-2a+4Ra$.
The lift has horizontal part modulo $D_6$ equal to an odd integral
tuple plus entries $-R,-R-2a,R,R,R,R$.
Choosing the unit correction at the second entry gives total
squared norm at most
\[
 h_q-2a+4Ra+5R^2+(R+2a)^2+1-2R-4a=2-4a<2,
\]
impossible.

Suppose both neighbors have multiplicity six and put $\delta=R-S$.
The opposite projection $q-n_1-n_2$ has squared norm $h_q+2\delta$
and horizontal part an odd integral tuple plus the residual
$(-R,-R,R,R,R,R)$. Consequently $\delta\ge0$.
When $\delta=0$, the square is complete with all multiplicities six.
In this case $\langle q,n_i\rangle=h_{n_i}/2=3/8$, so
$q=y+(n_1+n_2)/2$ with $y\perp n_1,n_2$ and $\|y\|^2=3/4$.
When $\delta>0$, the opposite class gives no lines, as follows.

Suppose a projection $w$ in that class has no signed relation
with $n_1,n_2,q$. Use the same averaging argument for this list,
taking the horizontal half entries for $n_i$ all positive off $i$
and its residual equal to $\delta e_i$. This is valid modulo $D_6$
by subtracting the horizontal parts of the two neighboring lifts
of multiplicity six. For $q$ take $b_3=e_1$ and
$r_3=R\mathbf{1}$. The odd correction sign is immaterial modulo
$D_6$. The averaging inequality now gives $T\ge3-\delta$,
since $h_q+6R^2=1+2R=3/2+\delta$.

The first two positions are half. The remaining four have
complementary activity patterns, of sizes $l$ and $4-l$ with
equal probabilities. The initial expected squared norm is $5/2$.
For $m>0$ active positions, choose all active signs opposite to
$s_3$, changing one of them if required. As $s_3$ flips, the
required parity changes because $b_3$ is odd integral. If $m$
is even, a change is needed half the time, so the mean cross term
on the active positions is $-2R(m-1)$. For odd $m$ it is at most
$-2R(m-2)$. Thus for sizes two and two, or one and three,
$T\le5/2<3-\delta$. For sizes zero and four, the latter choice
contributes $-3R$ unconditionally. When no position is active,
changing one half entry is required half the time, so with overall
probability $1/4$, at cost at most $2+4(R+\delta)$. Hence
$T\le3-2R+\delta<3-\delta$ since $R>\delta$. These contradictions
force a signed relation.

The projection $q-n_1-n_2$ gives no shortest lifts when $\delta>0$,
since the shortest horizontal norm is unchanged. For the other choices
$q\pm n_1\pm n_2$ the squared projected norms are $h_q+2h_{n_1}$
or $h_q+4h_{n_1}-2\delta$. There remain at least five or four
horizontal coordinates respectively at distance $R$ from the integers.
Adding $5R^2$ or $4R^2$ respectively gives more than two by
$0<\delta<1/2$, $h_q=1+2R-6R^2$ and $h_{n_1}=3/4-\delta^2$.
The square therefore has at most 20 lines unless it is complete.

For $N=2$ the internal classes contribute $30+32+4=66$ lines.
There are seven exterior squares, and at most four can be complete,
by the sum-free property for multiplicity six in the quotient of
order eight. If at most three are complete, we obtain
$66+3\cdot24+4\cdot20=218$ lines. To finish the case of four
complete squares it suffices to find one other square with at most
sixteen lines.
\paragraph{Two squares with the same signs.}
Suppose $N=2$, $a=0$ and four cosets of
$\langle n_1,n_2\rangle$ in $P/2P$ consist entirely of layers of
multiplicity six. Here $n_i$ also denotes the corresponding
projection of multiplicity sixteen, with exceptional position $i$.
As above, the four projections for such a square have representatives
\[
 y+(\pm n_1\pm n_2)/2,\qquad y\perp n_1,n_2,\qquad
 \|y\|^2=3/4.
\]
Their horizontal parts consist of odd-sum integral tuples plus
sign strings divided by four. Write $\epsilon$ for the string at
the $++$ vertex. Changing the sign of $n_i$ in the displayed
formula flips all signs of the string except at position $i$,
since the difference of the two lifts has projection $n_i$
and horizontal mask supported off $i$.

For two such squares with data $(y,\epsilon)$ and
$(y',\epsilon')$, the signs of $\epsilon,\epsilon'$ differ in
an even number of positions outside $i$, for $i=1,2$.
Indeed, subtracting the horizontal parts at the two ends of the
$n_i$ edge from the $++$ vertex yields modulo $D_6$ the signed
half-tuple with signs $\epsilon$ off $i$ and zero at $i$.
This coset is fixed by $n_i$. Hence there are at most two choices
for $(\epsilon_1,\epsilon_2)$ among the squares. Choose two
squares agreeing there. Let $j\in\{0,2,4\}$ be the number of
positions where their strings differ among the last four.

Subtract the $++$ lifts and add the first $++$ lift to the second
$--$ lift. We get projections $q=y-y'$ and $r=y+y'$ with horizontal
parts reducible to signed half-tuples on complementary supports
of sizes $j$ and $4-j$ among the last four positions. Both are nonzero
projections in the same quotient coset, on opposite vertices since
$r-q=2y'\equiv n_1+n_2\pmod{2P}$. Their reduced lifts have squared
norms summing to
$2\|y\|^2+2\|y'\|^2+1=4$, so each is shortest.

If $j=0$ or $4$, one vertex has multiplicity eight with support
the last four positions. The two adjacent vertices each contribute
two lines, since adding or subtracting $n_i$ leaves just one half-integral
position and squared projected norm $7/4$, and these are all
the projections by the preceding restriction for a sum with a
multiplicity-eight class. The opposite vertex contains a pure
vertical lift and thus has at most four lines. This gives
$8+2+2+4=16$ lines in all.

If $j=2$, both $q,r$ have squared norm $3/2$, and each vertex
contributes at most four lines. Neither adjacent vertex can carry
a layer of multiplicity eight, since $q\pm n_i$ have squared norm
$9/4$, contradicting the same restriction. Suppose there is
an adjacent layer of multiplicity five or six, of parameter $R$.
Apply the signed half-sum estimate to this layer, $n_i$ and $q$,
choosing the distinguished position $k$ where $n_i$ is half-integral,
$q$ has an integral horizontal coordinate and the third layer attains
its maximal residual. There is such a position since $n_i$ has
five half-integral positions and $q$ has just two. A signed relation
is impossible by the coordinates at $k$. The corrected rounding
error there is $1/4\pm R/2$ with equal probabilities. Thus its
deficit $1/16-R^2/4$, counted three times, exceeds the excess
in the projected average, since
\[
 3(1/16-R^2/4)
 -\frac{3/4+3/2+(1+2R-5R^2)-3}{4}
 =\tfrac12(1/2-R)^2>0.
\]
This is impossible, so all four vertices contribute at most four
lines each. In either case this square gives at most sixteen lines.

\subsection{Three or more exceptional projections}
Here $a=0$. Row 6 excludes lifts in sums of three distinct
exceptional classes, since an actual signed sum has squared norm
$9/4$. Row 7 bounds the weight of the sum of four by four, since
an actual signed sum again has squared norm greater than two and
a horizontal part supported in two positions cannot give
multiplicity at least five.

For $N=3$ there are three exterior cubes, namely the nonzero cosets
modulo the three exceptional classes. A cube containing a layer of
multiplicity eight contributes at most $8+6\cdot4+8=40$ lines by
the neighbor and opposite-corner bounds on each square face.
Otherwise consider its vertices in $B$. If one has two neighbors
in $B$, it must have multiplicity six. Either both neighbors
have multiplicity five, or their square is complete, by the
square argument. A complete face with any further vertex in $B$
forces the entire cube to be complete. Indeed, on every incident square with
two consecutive edges in $B$ and one such edge of multiplicities
six and six the fourth vertex also has multiplicity six.
In the absence of a complete face, any vertex of degree at least
two among the $B$ vertices has only multiplicity-five neighbors,
each of degree one. A component with such a center occupies
the center and two or three of its neighbors. More explicitly, taking the center at $000$ and two of its
neighbors at $100,010$, the vertices $110,101,011$ are
excluded by degree one, so only $001,111$ remain possible.
If $001$ is occupied as well, it is another multiplicity-five
neighbor. Hence in all cases there are at most five vertices
in $B$, with at least two of multiplicity five if there are five.
If all degrees are at most one, five vertices would induce at
least three edges by removing three vertices from the cube, more
than a matching allows. The bound is thus 40 unless the cube
is complete.

At most one cube can be complete. In such a cube the projected
vectors have representatives
$y+(\pm n_1\pm n_2\pm n_3)/2$ with $y\perp n_i$ and
$\|y\|^2=9/16$, by applying the square description in every
direction. Compare two complete cubes as for the complete squares.
Their sign strings at the all-positive vertices differ on a set
$K$ such that $|K\setminus\{i\}|$ is even for $i=1,2,3$.
Thus $K$ contains all or none of the first three positions and
an even number of the last three. The two projections $y-y'$ and
$y+y'$ have horizontal half masks $K$ and
$K\mathbin{\triangle}\{1,2,3\}$, by taking the difference of the
all-positive lifts and the sum of the first all-positive and second
all-negative lifts. Neither projection vanishes by distinctness of
the cubes. Their squared norms sum to $9/4$, so the horizontal
squared norms must sum to at least $7/4$.
For masks of sizes zero and three their sum is at most $1+3/4$,
with equality forcing the excluded odd integral coset at height
squared one. For sizes two and five their sum is $2/4+5/4$,
with equality giving another exceptional projection outside the
subspace. This too is impossible. The total is at most
$30+3\cdot16+3\cdot4+48+2\cdot40=218$.

For $N=4$ the single exterior coset splits into four squares.
The bound is $30+4\cdot16+6\cdot4+4+4\cdot24=218$.
Finally, for $N=5$ the exceptional projections generate $P$.
Otherwise, since they span modulo two, their index is odd, with
a nonzero quotient element of odd prime order $l$. Reduce its
$l-1$ nonzero multiples in each of the five orthogonal coordinates
to coefficients in $[-1/2,1/2]$. In each active coordinate the
mean squared coefficient is $(l+1)/(12l)\le1/9$, contradicting
the projected squared minimum greater than $1/2$ since
$5\cdot(3/4)/9<1/2$. Only the exceptional projections and the
signed sums of two of them can contribute. This gives
$30+5\cdot16+10\cdot4=150$ lines, finishing the proof.

\section{Projecting along \texorpdfstring{$E_6$}{E6}}
\label{sec:E6}
Suppose $L$ contains $B=E_6$ at squared minimum two but contains no
$D_6$ at this scale. We prove that $L$ has at most 215 shortest lines.
The key is that three projection classes of multiplicity six summing to
zero must already have representatives summing to zero after sign
changes. This excludes the seven nonzero elements of a binary
three-space from all having multiplicity six.

\paragraph{The section and the projection.}
Use the model
\[
 B=(D_5\times\{0\})+\Z(s,t),\qquad
 s=(1/2,\ldots,1/2),\quad t=\sqrt3/2.
\]
This even lattice has Gram determinant three and 36 root lines,
from the 40 roots of $D_5$ and the 32 spinor roots
$\pm(s',t)$ with $s'$ an even sign change of $s$.
Its covering radius squared is at most $4/3$. Indeed write a point
as $(x,\tau t)$ with $0\le\tau\le1/2$, using translations and
overall negation. Let $u_i$ be the coordinate distances of $x$ to
the integers, $U=\sum_i u_i$, $M=\max_i u_i$ and $N=1/2-\min_i u_i$.
Rounding and correcting parity on layers zero and one gives the
following two upper bounds on squared distance.
\[
 1+M(U-2)+3\tau^2/4,\qquad
 1+N(1/2-U)+3(1-\tau)^2/4.
\]
For $U\le2$ use the first. Otherwise use the first for $\tau\le1/3$
and the second for $\tau\ge1/3$. Equality requires
$\tau=1/3$, all $u_i=1/2$ and $x-s$ an odd-sum integer tuple.

Thus $B$ is primitive. Its rank-five projection lattice $P$ has
squared minimum strictly above $2/3$, since equality would give
the missing $D_6$. To see this, subtract $(s,t)$ from a lift as in the equality
case, leaving an odd integer part on the first five axes and a
perpendicular part of squared norm $4t^2/9+2/3=1$.

\subsection{The 27 dual vectors}
Write $\nu=(0,2/\sqrt3)$, so $\nu+B$ generates the group $B^*/B$
of order three. The vectors of squared norm $4/3$ in this coset
form a set $V$ consisting of
\[
 \nu,\qquad (s',1/(2\sqrt3))\quad
   \text{with an odd number of minus signs},\qquad
 (\pm e_i,-1/\sqrt3).
\]
This follows by inspecting the last coordinate. Root reflections
preserve the class and act transitively on $V$. Indeed two vectors
whose difference is a root are exchanged by the reflection in this
root. Every middle vector differs from $\nu$ by a root, and each
last vector differs from some middle vector by a root.
The roots themselves are transitive under reflections, since any
two roots of inner product one are interchanged by reflecting in
their difference, the $D_5$ roots are transitive and every spinor
root pairs to one with a $D_5$ root.

For each root $r$, exactly six $v\in V$ have $v\cdot r=1$,
by checking $r=(e_1-e_2,0)$. The vectors $r/2-v$ for these six
choices form a centered regular simplex spanning $r^\perp$ inside
the six-space since they have squared radius $5/6$ and pairwise squared
distances two by evenness and the diameter bound.

The 63 nonzero classes of $B/2B$ consist of 36 root classes and
27 classes $3v$ with $v\in V$. Indeed the first have
$Q(b)=\|b\|^2/2\bmod2$ equal to one, and the latter have value
zero. Root lines give distinct classes by parity, and differences
between distinct members of $V$ belong to $B$ and have squared norm
less than eight, so they cannot vanish modulo $2B$, even after
multiplication by three. For every $v\in V$, the class $3v$ has
five mutually orthogonal representatives of squared length four,
since for $v=\nu$ the coset $3\nu/2+B$ contains all $(\pm e_i,0)$.

\paragraph{One projected pair per class.}
Take shortest lifts $l,l'$ above projections in the same class of
$P/2P$. Their sum has parity in $L/2L$ represented by an element
of $B$, since the projected sum belongs to $2P$. For two different
shortest lines this parity is nonzero. If their projected pairs
are distinct, neither $l+l'$ nor $l-l'$ is horizontal. The shorter
signed sum has squared norm at most four, so cannot have a root
class, since distinct lines in one parity class have squared norms
summing to at least eight. In a class $3v$ it and the other signed
sum must both have squared norm four, giving two further lines
besides the five horizontal ones. These seven lines are orthogonal
by parity, and their half-sums and half-differences yield $D_7$,
a contradiction. Thus every contributing class has only one
projected pair.

Within a layer the horizontal parts have squared radius below $4/3$,
so distinct lifts have squared distance two or four by evenness.
A distance squared four would again give a class $3v$, with five
horizontal lines of squared norm four. The sum of the two lifts
adds a sixth line, yielding $D_6$. Hence only squared distances two
occur. The lifts form a regular simplex of at most seven points.
Seven are impossible, since their differences would generate a
full-rank $A_6$ inside $B$, whereas the Gram determinants seven
and three have ratio different from an integer square. This proves
the bound of six per class.

\subsection{Layers of size six}
In this case the differences generate $A_5$ of Gram determinant six.
It is primitive in $B$, because no square greater than one divides six.
Its perpendicular section in $B$ is generated by some $r$, with
$\|r\|^2=d$. The index $I$ of $A_5\oplus\Z r$ in $B$
satisfies $6d=3I^2$. The quotient embeds by projection into each
of $A_5^*/A_5$ and $(\Z r)^*/\Z r$, by primitivity.
The former group is cyclic of order six, generated by
$w=e_1-\mathbf{1}/6$ in the standard zero-sum model of $A_5$.
Thus $I=2$ or $6$. In the second case $d=18$, and a lift of $w$
can be reduced to $(w,\pm r/6)$ since the image in the second
group also has order six. Its squared length is $5/6+18/36<2$,
a contradiction. Consequently $I=2$ and $r$ is a root.

In these coordinates the six horizontal parts are
$e_i-\mathbf{1}/6+\lambda r$ with $|\lambda|<1/2$, by their
common squared norm below $4/3$. The vector $w+r/2$ belongs
to $B^*$ since it pairs integrally with $A_5$, with $r$, and with the
remaining coset representative $3w+r/2$.
Its squared norm $4/3$ rules out membership in $B$.
Choosing a sign for the projection and the sign of the root
independently, the horizontal coset therefore has the form
\[
 \nu+u r+B,\qquad 0<u\le1/2,\qquad
 h=\|p\|^2=2/3+2u-2u^2 .
\]
Here $u=1/2-|\lambda|$.

\paragraph{Triples of six-point layers.}
Let three such nonzero classes sum to zero. Use the orientations
above, with projections $p_i$ and offsets $\nu+u_i r_i$.
Choose a horizontal correction from $\tfrac12 B$ to make the
half-sum of the three lifts a lattice vector. The same correction
works after changing any signs. Keep the four choices with zero
or one minus sign. Set $a_i=u_i r_i$,
$z_0=(a_1+a_2+a_3)/2$, $z_i=z_0-a_i$ for $1\le i\le3$.
The four horizontal cosets are
\[
 c/2+z_0+B,\qquad c/2-\nu+z_i+B\quad(1\le i\le3)
\]
for some $c\in B$ since $3\nu\in B$. The average of the squared
projected norms plus $\|z_i\|^2$ over these four choices is
\[
 C=\tfrac14\sum_{j=1}^3(h_j+\|a_j\|^2)
 =\tfrac12+\tfrac12\sum_{j=1}^3 u_j\le5/4.
\]
We show that the mean squared length after choosing horizontal
representatives is strictly less than two. This forces at least one
vanishing projection and proves the signed relation.

\begin{enumerate}
\item If $c=0$ modulo $2B$, use the zero offset for $z_0$ and choose
$-v$ for each $z_i$, $i\ge1$, maximizing $v\cdot z_i$ over $v\in V$.
Write $H(z)=\max_{v\in V}v\cdot z$. For $\{i,j,k\}=\{1,2,3\}$,
$H(z_i)+H(z_j)\ge H(a_k)\ge u_k$. The mean squared length is at
most $C+1-\tfrac12\sum_i H(z_i)\le3/2+\tfrac14\sum_i u_i<2$.
\item For $c$ a root $r$ modulo $2B$, use either $\pm r/2$ for
the first offset and the six simplex offsets $r/2-v$ described
above for each other offset. Each set has mean zero, giving a
mean bound $C+(1/2+3\cdot5/6)/4\le2$. Equality even after
minimizing each choice requires all $u_i=1/2$, $z_0\perp r$
and all other $z_i$ parallel to $r$. Then $z_0=z_1+z_2+z_3=0$
and all $a_i$ are parallel to $r$, impossible for three vectors
of equal positive length summing to zero.
\item For $c=3v$ modulo $2B$ use the ten centered unit offsets in
$3v/2+B$ for the first choice and $v/2$ for the others.
The mean bound becomes
$C+1/2+v\cdot z_0/4\le C+1/2+\sum_i u_i/8<2$,
since the integral products $v\cdot r_i$ have absolute value at
most one by Cauchy--Schwarz.
\end{enumerate}

\paragraph{Excluding a binary three-space.}
The classes of size six cannot contain all seven nonzero elements of
a three-dimensional subspace of $P/2P$. Indeed choose independent
classes $a,b,c$ in it. Their representatives $p,q,r$ are linearly
independent over the reals by independence modulo two. Orient them
so that $a+b$ and $a+c$ have representatives $p+q$ and $p+r$.
The triple relations force $b+c$ to have representative $q-r$ up
to sign. Then $a+b+c$ must have representative $p+q+r$ by the
first two sums, but this cannot equal $\pm p\pm(q-r)$.
If at most six nonzero classes were missing from the set of
size-six classes, take their set together with zero, of size at most
seven. Starting with the zero space $W$, choose a vector outside
the sum of this set and $W$ and adjoin it to $W$. This is possible
until the dimension is three since $7\cdot4<32$, and all nonzero
elements produced are size-six classes, a contradiction.
Hence at least seven classes contribute at most five lines each.
The zero class has no nonzero projections of squared norm at most
two, and we conclude $m\le36+31\cdot6-7=215$.
This completes the proof of Proposition~\ref{pr:sections}.\qed

\section{Intersections of five-dimensional checkerboard sections}\label{sec:d5}
It remains to prove Proposition~\ref{pr:ratio}. Assume that $m\ge220$
and that $L$ contains neither $D_6$ nor $E_6$. The inequality
$k_g\le5$ follows from the half-sum construction of Section~\ref{sec:cost}.
For the second inequality we fix a $D_5$ and count other copies
of $D_5$ meeting it in a $D_4$. If $L$ has no $D_5$ then $X_5=0$
and there is nothing to prove.

\subsection{The large layers of a five-dimensional section}
Fix a copy of $D_5$. Rounding and correcting parity on the coordinate
with largest rounding error gives covering radius squared at most $5/4$.
Hence this section is primitive, its projection $P$ of rank six has
squared minimum at least $3/4$, and equality would give $E_6$
by adjoining a spinor. An odd integral lift at projected squared
length one likewise gives $D_6$.

For clarity, if the distances from the five coordinates to the
integers are $u_i$ with maximum $M$, rounding costs at most
$\sum u_i^2+1-2M\le 5M^2+1-2M$. Equality at $5/4$ requires
five half-integer entries. With $s\ge1$ half-integer entries
there are $2^{s-1}$ nearest points. With none there is one unless
the rounded tuple is odd-sum, in which case a correction is needed
at any maximal position. For $M>0$ the multiplicity is then at
most five. The odd integral case for a shortest lift was excluded above.

Each class of $P/2P$ contains at most one nonzero projected pair
with shortest lifts. Indeed the parity of the sum of two such lifts
over different pairs is represented in $D_5/2D_5$, as in the
$E_6$ proof. Its 31 nonzero classes consist of the 20 root classes,
the common class of the $2e_i$, and ten classes given by four
entries $\pm1$ with a prescribed sign parity. For each of the five
supports there are two such classes, each containing four lines
of squared norm four. Neither signed sum is horizontal. The shorter
one cannot be in a root class, and in the remaining classes both
signed sums would have squared norm four. They would give two
new lines besides at least four horizontal ones, producing $D_6$.
The zero class of $P/2P$ supplies only the 20 horizontal lines
by the strict bound on the projected minimum.

Call a projected pair $\pm p$ large if it has exactly eight shortest
lifts over one sign. Such a lift has four half-integral coordinates in
the section, with a remaining entry $a$, $|a|<1/2$, at one exceptional
position. We call this position its type. In particular
$\|p\|^2=1-a^2$. There are at most two large pairs of a given type.
Indeed the four half-integral entries give two spinor cosets modulo
$D_4$. Two pairs with the same type and same coset have perpendicular
parts $u=(a,p)$ and $v=(b,q)$ of length one. Their sum and difference
lift with zero first four coordinates, so $u\perp v$.
After the triality transformation of $D_4$ taking this spinor coset to
the odd integral coset, the two lifts with $D_4$ generate $D_6$.
Here triality may be realized by a $4\times4$ Hadamard matrix divided
by two, with a coordinate sign change if needed.

For distinct types,
$|\langle p,q\rangle|\le1/4$. Indeed the three shared half-integral
positions become integral in either signed sum. Rounding the other
two at errors $1/2-|a|,1/2-|b|$ and correcting parity on the larger
error gives squared norm at most
$1/2+a^2+b^2-\bigl||a|-|b|\bigr|$ in the first five coordinates,
which gives the claim.

\begin{lemma}\label{lem:five}
There are at most five large projected pairs over a fixed $D_5$.
\end{lemma}

We prove Lemma~\ref{lem:five} in the next three subsections. A large
pair gives a nonzero class of $P/2P$, and different pairs give
different classes. We first determine the possible multiplicities
of sums of two or three such classes.

\subsection{Sums of two or three large classes}
We call a class occupied if it has a projection of a shortest lift.
For two or three distinct large classes, every such projection
in their sum class is a signed sum of the chosen large projections.

To prove this claim, take $k=2$ or $3$ large lifts
$(b_i+a_i e_{j_i},p_i)$, where $j_i$ is the type, $|a_i|<1/2$ and
$b_i$ has four entries $\pm1/2$ and vanishes at $j_i$. Let $(z,s)$
be a shortest lift in the sum class. Suppose no choice of signs makes
$s+\sum_i\epsilon_i p_i$ zero. With independent uniform signs the
half-sums of the lifts can be corrected horizontally by the same vector
of $\tfrac12D_5$ for all signs. Thus the corrected vectors lie in $L$
and have the form
\[
 \tfrac12\left(D+z+\sum_i\epsilon_i a_i e_{j_i},
                    s+\sum_i\epsilon_i p_i\right),
 \qquad D\in\sum_i\epsilon_i b_i+d+2D_5
\]
for a fixed $d\in D_5$. Choose representatives of $D$ symmetrically
under simultaneous sign reversal, possible since $-d\equiv d\pmod{2D_5}$.
Averaging four times the squared norms gives
\[
  8\le k+2+\mathbb E\left(\|D\|^2+
                2\sum_i\epsilon_i a_i D_{j_i}\right).
\]
Indeed $\mathbb E D=0$, $\|z\|^2+\|s\|^2=2$ and
$a_i^2+\|p_i\|^2=1$.

The residue modulo two in each position of $D$ is fixed, subject
only to one extra rule on the coordinate sum modulo four. Initially
reduce each entry to $0$, $\pm1/2$, or $\pm1$, calling the last
positions active. If there are active positions, choose their signs
uniformly subject to the sum rule. With at least two active positions
each such sign is unbiased. Without active positions we may need to
change one entry $\pm1/2$ to $\mp3/2$, at squared cost two.

\emph{Two distinct types.} At either type the initial entry is $\pm1/2$,
depending only on the other sign. Each of the remaining three
positions is active with probability $1/2$. Reversing either sign
complements the active set, so the probability of no active position
is at most $1/2$. When a change of a half-entry is needed, choose
one of the two types uniformly. The resulting conditional mean at
each type still has absolute value $1/2$. Thus
$\mathbb E\|D\|^2\le2+1$ and the expected cross term is at most
$|a_1|+|a_2|<1$, a contradiction.

\emph{Two equal types.} The type position is integral, of fixed parity.
The number of active positions among the other four alternates
between $l$ and $4-l$ with equal probability. The total number of
active positions is odd, since $b_1,b_2$ represent opposite spinor
cosets on the four axes and $d$ is even-sum. Hence the sum rule
always permits minimal reductions and $\mathbb E\|D\|^2\le3$.
The type position has mean zero conditionally on the signs except
possibly when it alone is active, with probability at most $1/2$.
The expected cross term is again at most $|a_1|+|a_2|<1$.

\emph{Three distinct types.} Two positions reduce to $\pm1/2$ and the
three types are each active with probability $1/2$. The activity bits
are, up to fixed offsets, the three pairwise sign products, so they
are uniform on four patterns of fixed parity. The initial expected
squared norm is two. For even parity a change is needed at most
one quarter of the time, giving at most $2+1/2$ and zero expected
cross term. For odd parity only the singleton patterns can contribute
to the expected cross term, by less than one each, giving a total
below $2+3/4$.

\emph{Three types with a repetition.} Write $j_1=j_2\ne j_3$.
The only possible active position is $j_3$, active with probability
$1/2$. The other four entries reduce to $\pm1/2$. Change an unused
position if needed, giving $\mathbb E\|D\|^2\le1+1/2+1$.
At $j_1$ the reduced value depends only on $\epsilon_3$.
When $j_3$ is active its sign reverses upon flipping
$\epsilon_1,\epsilon_2$ together. Indeed all residues modulo two
are unchanged while the required sum modulo four changes by two
since $b_1,b_2$ represent opposite spinor cosets. This makes the
expected cross term zero. These contradictions prove the claim.

\paragraph{Counting the resulting lifts.}
The sum class of two large pairs contains at most one projected pair
with shortest lifts. For equal types put $A_\pm=|a_1\pm a_2|$.
The two signed sums have minimum horizontal squared lengths
$(1-A_\pm)^2$ by the opposite spinor cosets. For distinct types put
$u=|a_1|$, $v=|a_2|$. The two signed sums have minimum horizontal
squared lengths
\[
  1/2+u^2+v^2-(u+v),\qquad
  1/2+u^2+v^2-|u-v|,
\]
in some order. Indeed when $uv>0$ the two nearest integer tuples have
opposite parities. The three common positions reverse their sum parity
and the other two together preserve theirs. A parity correction costs
$2\min(u,v)$. The formulas coincide for $uv=0$. The sum of the two minimum total squared
lengths is therefore $5-2\max(u,v)>4$ for distinct types, and
$6-4\max(|a_1|,|a_2|)>4$ for equal types. This proves uniqueness
up to sign. Equal types have multiplicity at most one, as the
odd integral coset giving $D_6$ is excluded at squared height one.
Distinct types have multiplicity at most two, and two requires
$u=v$ and $|\langle p_1,p_2\rangle|=1/4$. Indeed two ties require
$u=v=0$, or equal nonzero errors with parity correction.

A triple with a repeated type has an empty sum class. For signed
representatives $p_1,p_2$ of the same type put $A=|a_1+a_2|$,
using their signed exceptional entries, and let the other representative
be $p_3$ with $t=|a_3|$. Then
$\|p_1+p_2\|^2\ge1+2A-A^2$, strictly at $A=0$ since $D_6$ is
absent. By the cross-type inner product bound,
\[
  \|p_1+p_2+p_3\|^2\ge1+2A-A^2-t^2.
\]
The horizontal part has three common half-integral positions and
two further rounding errors $|1/2-A|,t$, hence minimum squared
length $1-A+A^2+t^2$. The total is strictly above two.

For three different types there are exactly two half-integral
positions in the sum and the horizontal minimum squared length is
$1/2+\sum_i a_i^2$. The squared projected length is at least
$3-\sum_i a_i^2-6/4$ by the cross-type bound. Thus the sum class is
occupied precisely when signs exist giving all three projected inner
products $-1/4$. Those signs are unique up to simultaneous reversal,
giving exactly two shortest lines. Such a triangle requires equal
absolute exceptional entries, by the pairwise rounding bound.

\subsection{Dependent classes}
The pair and triple rules exclude any dependence of length at most
four among large classes, since neither a pair nor a triple of other
large classes can have a sum of multiplicity eight. There are at most eight large classes.
Indeed among nine one could take a three-dimensional binary space
of dependencies. Its seven nonzero words each have weight at least
five and their weights sum to at most $4\cdot9=36$. At least six
words would have weight five, whereas at most four words have odd
weight.

Call a class heavy if it has multiplicity at least three. Here and in the remainder of this section we use only nonzero projected classes. In a heavy
layer write the horizontal part as an odd integral vector plus a
residual $a$ of maximum absolute entry $R\in(0,1/2]$, attained in
at least three positions, by the rounding rule. For $R=1/2$ one
may adjust the sign of a tie to ensure odd parity.
For the projected vector $p$ this gives
$\|(a,p)\|^2=1+2R$.

Suppose two heavy classes sum to a large one. Use the same residual
representation also for the large class, where $R_1=1/2$ on four
positions. We claim the three projections admit a signed relation.
Otherwise each signed half-sum of the $(a_i,p_i)$ can be
corrected into $L$ by adding half of an odd integral tuple,
since three odd shifts were made. Start with the same correction
for all half-sums of the original lifts. After the odd shifts the
support $B$ of the half-integral correction entries is still fixed
and has odd size $r$. Reducing modulo $D_5$ leaves entries
$\pm1/2$ on $B$, subject to one parity constraint which reverses
whenever any one input sign reverses.

On $r-1$ positions in $B$ where the large layer has a half-integral
entry, choose each correction sign opposite to that layer's signed
residual. Averaging the other two input signs gives a saving of $1/4$ per position,
relative to the correction's squared norm alone. The last correction
sign is a fixed sign times the product of all three input signs,
since $r-1$ is even. Its mean cross term is zero. Averaging over the
eight choices therefore gives
\[
  2\le (3+2\sum_i R_i+r)/4-(r-1)/4\le7/4,
\]
a contradiction.

For a heavy layer let its maximal set consist of the positions
attaining $R$. Call a heavy layer A if its maximal set has at least
four positions, B if it has three. In particular B layers have
multiplicity at most four.

Orient the two heavy projections to sum to a signed large projection
of type $i$. If one heavy layer is A, the two maximal sets meet
outside position $i$. Comparing residuals modulo one there gives
$R_2+R_3=1/2$. Consequently the two residuals align and are maximal
at all four positions off $i$, and both layers are A.
The spinor class at these four positions is determined by either
heavy layer alone. Indeed the remaining entry of the signed residual
sum is in $[-1/2,1/2]$ and must equal the exceptional entry, of
absolute value strictly below $1/2$, while the two odd integral
shifts sum into $D_5$. Simultaneous reversal on four positions does
not affect the spinor class. If both layers are B their maximal
sets cannot meet off $i$ by the same reasoning, so both contain
$i$ and are complementary on the four remaining positions.

Suppose the number of large classes is at least six. Take six of
them containing a dependence of length five or six, if possible.
They span a subgroup $U$ of order 32, as two independent relations
would have their three nonzero combinations of total weight at
most 12.

If these six sum to zero, every occupied triple sum would give a
signed relation on the six projections, by applying the signed sum
result to both triples and using uniqueness of the projected pair
with shortest lifts. A singleton type makes integrality impossible
at its exceptional position. Otherwise there are three paired types,
the two exceptional entries of each must cancel, and the two
spinor cosets in each pair differ, giving an odd integral horizontal
sum. Thus all ten triple sums are empty. The subgroup contributes at
most $20+6\cdot8+15\cdot2=98$ shortest lines.

If five of the six sum to zero, each pair sum among the five is
also a triple sum. An occupied pair sum therefore gives an actual
signed relation on the five projections. Their signed horizontal
parts must sum to an integral tuple, so all five types occur and
all exceptional entries vanish. The five unit projections sum to
zero after orientation, forcing all mutual products to equal
$-1/4$. In this simplex case let $p_1,\ldots,p_5$ have the indicated
orientations and let $p_6$ be the additional projection, of the
same type as $p_1$. The first 16 classes give at most
$20+5\cdot8+10\cdot2=80$ lines. In their translate by the sixth
class, that class and its five neighbors give at most
$8+1+4\cdot2=17$ lines. Of the ten remaining triple sums, only
triples $6,i,j$ with $2\le i<j\le5$ can be occupied. They require
the sixth exceptional entry to vanish and
$\langle p_6,p_i\rangle=\langle p_6,p_j\rangle=\pm1/4$.
When the entry vanishes, $|\langle p_6,p_1\rangle|<1/2$ because
the opposite spinor classes give odd integral horizontal parts
in both signed sums and equality would give $D_6$. As the five
products with $p_6$ sum to zero, at most two of the last four
can equal $1/4$, and at most two can equal $-1/4$. Thus at most
two such triples contribute, and $U$ gives at most
$80+17+4=101$ lines.

If none of the ten pair sums among the first five is occupied, the 16 classes generated by the five contribute just
$20+5\cdot8=60$ lines. Translating by the sixth class gives at
most $8+5\cdot2+10\cdot2=38$ further lines by the pair and
triple rules. Thus $U$ again contributes at most 98 lines.

Among the six large pairs some two have the same type $i$, with
different spinor classes. Partition the coset outside $U$ into
eight squares along these two directions. Count each additional
large class temporarily as five lines. An A vertex cannot have
two heavy neighbors in such a square because the required spinor
classes differ, and every heavy neighbor of A is itself A. Hence
a square containing A has at most two heavy vertices and contributes
at most $5+5+2+2=14$ lines. A square with no A and at most three B
also contributes at most $4+4+4+2=14$.

Pair each square with its translate along a third large direction,
necessarily of type $j\ne i$. If one square consists of four B
vertices then its vertices have alternating maximal sets, of which
only one contains $j$. Thus the translated square has no A and at
most two B, so together these squares contribute at most
$16+4+4+2+2=28$ lines. Restoring the true counts of the at most
two additional large classes, the overall bound is
$101+4\cdot28+2\cdot3=219$.

Finally if no five- or six-term relation exists and there are at
least seven large classes, choose seven of them. They must sum to
zero, with each nonzero class a sum of at most three of them.
The pair and triple rules thus give at most
$20+7\cdot8+56\cdot2=188$ lines. It remains to handle exactly
six independent large classes.

\subsection{Six independent classes}
Suppose there are exactly six large classes, all independent. No four of different
types admit signs with all six projected inner products $-1/4$.
Indeed all absolute exceptional entries would equal some $t$. The
signed sum would have squared projected norm $1-4t^2$. The horizontal
part has four rounding errors $1/2-t$ and one zero, giving squared
distance at most $4(1/2-t)^2+2t$. The projection is nonzero by
independence, forcing $t=0$. In that case the sum itself gives a
large class of the fifth type. This is impossible when there are
exactly six large classes, all independent.

Under that hypothesis, any four large classes of distinct types give
at most two occupied triple sums. Three occupied triples would share
a vertex. Orient all other projections to pair negatively with this
vertex. Each of the three triangles then forces one more inner
product $-1/4$, yielding the forbidden four. Thus there are at most
eight occupied triple sums altogether. For type counts $(2,2,2)$
there are only eight eligible triples. For $(2,2,1,1)$ the four
choices of four different types cover every eligible triple. For
$(2,1,1,1,1)$ use the eight choices of one member of the repeated
type and three singletons. Each eligible triple occurs twice.

\paragraph{Completion of the independent case.}
Express all classes in the six independent labels. The 15 classes
of weight two give at most 29 lines, since some type is repeated.
The 20 classes of weight three give at most 16 lines by the triangle
count. In the 22 classes of weight at least four a layer with
multiplicity five is of type A in the preceding count. On the two
directions of a repeated type there cannot be three such layers
in one square. Fixing four or three ones on the other four positions
gives one full square and four sets of three vertices, respectively.
Thus at least $2+4=6$ of the 22 classes have multiplicity at most
four. We conclude that
\[
 m\le20+6\cdot8+29+16+22\cdot5-6=217 .
\]
This proves Lemma~\ref{lem:five}.\qed

\subsection{The incidence count}
A class of $k=4$ or $5$ orthogonal lines of squared norm four
gives a $D_k$ by taking their pairwise half-sums and half-differences.
Conversely, inside a $D_5$ the only such frame of size five
consists of the coordinate lines $2e_i$, as follows from the
parity list above. Since $D_5$ is primitive, no two of its
internal classes merge in $L/2L$. It follows that $X_5$ counts the
$D_5$ sections. Inside $D_4$ there are three frames of size four,
the coordinate frame and the two sign parities of $(\pm1)^4$.
They are interchanged by triality. The section is primitive by
the rounding bound, so the three classes are distinct in $L/2L$.

Count all $D_4$ sections $B$. Each of its three frames gives either
a class of size four, or a class of size five extending $B$ to a
$D_5$. These exhaust the extensions. Indeed within a $D_5$ each
$D_4$ has a frame of four lines in one parity class, and a frame
extending it to five is obtained by the following direct argument.
A root subsystem of type $D_4$ in $D_5$ uses four coordinate axes. To check this,
take a central simple root $e_1-e_2$ and three pairwise orthogonal
neighbors having inner product $-1$ with it. Each neighbor uses
one of the first two axes and one further axis. Two must use the
same first axis and hence the same further axis with opposite signs.
The third uses the other first axis and a distinct further axis.
The subsystem therefore spans a coordinate four-space and equals
the $D_4$ there by determinant. Thus each $D_5$ contains exactly
five such sections. Writing $d_B$ for the number of extensions,
we have
\[
 3\sum_B1=X_4+5X_5,\qquad \sum_Bd_B=5X_5.
\]

Two extensions of $B$ use distinct frames since six orthogonal
lines in a single class would yield $D_6$. Relative to one
extension take $B$ on the first four axes. After a triality
change the unit axis of the other extension is a vector $(a,p)$
perpendicular to $B$ and lifts together with the four-entry spinor
coset of that other frame. Hence $1-a^2=\|p\|^2>3/4$, since
$p=0$ would put the second extension in the primitive first one.
This gives a large projected pair of type five. Its type determines
$B$ and its horizontal coset determines the spinor class. For a
fixed sign of $p$ there is at most one such $a$ in $(-1/2,1/2)$,
as the fifth coordinates of any two lifts differ by an integer.
Consequently the extensions counted from a fixed $D_5$ inject
into its large pairs. By Lemma~\ref{lem:five} we obtain
\[
 5X_5\ge\sum_Bd_B(d_B-1)\ge\sum_B(4d_B-6)
      =10X_5-2X_4.
\]
The middle inequality holds for integral $d_B$. This proves
Proposition~\ref{pr:ratio} and completes the proofs of Theorems~\ref{th:main} and~\ref{th:weak}.\qed

\end{document}